\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Exact Range-LIS under Updates: Algorithms and Conditional Lower Bounds},pdfauthor={Joshua Andersson}}
\usepackage[nameinlink,capitalise]{cleveref}
\newcommand{\tO}{\widetilde{O}}
\newcommand{\LIS}{\operatorname{LIS}}
\newcommand{\eps}{\varepsilon}

\newcommand{\Lg}{L}              
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\crefname{conjecture}{Conjecture}{Conjectures}

\title{Exact Range-LIS under Updates:\\ Algorithms and Conditional Lower Bounds}
\author{Joshua Andersson\\
\normalsize Master's student, Chalmers University of Technology, Gothenburg, Sweden\\
\normalsize ORCID: \href{https://orcid.org/0009-0001-6927-7740}{0009-0001-6927-7740}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We maintain an array of $n$ integers under point assignments $A[x]:=y$ and answer queries for the exact length of a longest
strictly increasing subsequence (LIS) of a subarray $A[l..r]$. For every $3/4\le a\le 1$ we give a randomised structure with
expected amortised update time $\tO(n^{a})$ and worst-case query time $\tO(n^{3-3a})$; at $a=3/4$ both are $\tO(n^{3/4})$. This holds for any polynomial number of operations, fixed in advance, against adversaries that see only the answers (not the running times), and then all answers are correct with high probability. Preprocessing time and space are $\tO(n^{2-a})$. The main part is a deterministic structure that may be of independent interest: for any cap $\tau\ge1$ fixed in advance it answers $\min(\tau,\LIS(A[l..r]))$ in $O(\log^2 n)$ worst-case time with amortised update time $\tO(\tau)$. In the other direction, we show that under the online matrix-vector (OMv) conjecture amortised update time $n^{a}$ and query time $n^{b}$ require $2a+b\ge 1$ and $a+2b\ge 1$, if preprocessing is polynomial. For equal update and query times this is the known bound $n^{1/3-o(1)}$. The new trade-off shows that polylogarithmic updates force almost linear queries, and
polylogarithmic queries force almost linear updates. The upper bounds, with running times counted in an explicit step model, and the reductions behind the lower bounds, with declared costs, are formalised in Lean~4. The results, the proofs and the
formalisation were produced by an AI system, directed by the author.
\end{abstract}
\section{Introduction}\label{sec:intro}
The longest increasing subsequence (LIS) of an array of $n$ numbers can be computed in $O(n\log n)$ time. We study the
version in which the array changes and the questions are about parts of it. An \emph{assignment} sets $A[x]:=y$. A \emph{range query} $(l,r)$ with $1\le l\le r\le n$ asks for $\LIS(A[l..r])$, the exact length of a longest strictly increasing subsequence of $A[l..r]$. Values may repeat, and positions may be empty, in the beginning and after an assignment.

Two simple solutions mark the ends of the possible trade-off ($\tO$ hides factors polylogarithmic in $n$). One stores only the array and computes every answer from scratch:
updates take constant time and queries $\tO(n)$. The other rebuilds a static range-LIS index after every update~\cite{Tiskin,KS21}: queries take
polylogarithmic time and updates $\tO(n)$. We ask what lies between them.

\paragraph{Upper bounds.}
Throughout, $\Lg=\lfloor\log_2(n+2)\rfloor+1$. 

\begin{theorem}[Capped range-LIS]\label{thm:capped}
For every $n\ge1$ and every cap $\tau\ge 0$ fixed in advance there is a deterministic structure for an array of $n$ positions that answers
$\min(\tau,\LIS(A[l..r]))$ in $O(\Lg^2)$ worst-case time and performs assignments in $O((\tau+1)\Lg^5)$ amortised time.
Preprocessing, and any single assignment, take $O(n\Lg^4)$ time; the space is $O(n\Lg^5)$.
\end{theorem}

For small $\tau$ both operations are fast. Combined with random sampling for the long answers, it gives a trade-off for the exact
problem.

\begin{theorem}[Range-LIS]\label{thm:upper}
Let $n\ge1$ and $3/4\le a\le 1$, let $T\ge1$ be a number of operations and $0<\delta\le1$, all fixed in advance, and put $\Lambda=1+\ln(nT/\delta)$.
There is a randomised structure for an array of $n$ positions such that, against every adversary that sees only the answers, all
answers among the first $T$ operations are exact with probability at least $1-\delta$. A query takes $O(n^{3-3a}\Lg^2\Lambda)$ time in the worst case.
For $t\le T$ let $m$ be the expected number of assignments among the first $t$ operations if every query is answered exactly; for an adversary that ignores the answers and uses no randomness, this is simply their number. The assignments among the first $t$ operations take
$O\bigl((m\,n^{a}+t\,\delta\,n^{3-3a})\Lg^5\Lambda\bigr)$ time in total, in expectation. Preprocessing and any single assignment take
$O(n^{2-a}\Lg^4\Lambda)$ time, and the space is $O(n^{2-a}\Lg^5\Lambda)$.
\end{theorem}

The term with $t\,\delta$ pays for the runs in which some answer is wrong. If $T$ is polynomial in $n$, we can choose $\delta=1/(nT)$; then $\Lambda=O(\Lg)$ and this term is negligible. So at $a=3/4$ an update takes $\tO(n^{3/4})$ expected amortised time and a query $\tO(n^{3/4})$ time. At $a=1$ the bound is that of rebuilding a static index. The same exponents hold, with amortised bounds, when
elements are inserted and deleted at arbitrary positions in a list whose maximum length is fixed in advance (\cref{pivots:thm-indel}). These results are about exponents: the constants and the logarithmic factors are large.

\paragraph{Lower bounds.}
The bounds in the other direction are conditional on the online matrix-vector (OMv) conjecture of Henzinger, Krinninger, Nanongkai and
Saranurak~\cite{HKNS15}.

We say that a structure has amortised update time $U(N)$ and query time $Q(N)$ if, from every initial array of length $N\ge1$, every sequence of $t_u$ assignments and $t_q$ queries takes $O\bigl((N+t_u)\,U(N)+(N+t_q)\,Q(N)\bigr)$ time in total after preprocessing. Worst-case bounds imply
this, as do amortised bounds without the terms $N$. The model is the word RAM with $\Theta(\log N)$-bit words.

\begin{theorem}[Conditional lower bounds]\label{thm:lower}
Assume the OMv conjecture. Let $a,b\ge0$ and suppose a deterministic structure for exact range-LIS under point assignments, on arrays of length
$N$ with values in $\{1,\dots,2N\}$, has preprocessing time polynomial in $N$, amortised update time $N^{a}$ and amortised query time $N^{b}$.
Then $2a+b\ge1$ and $a+2b\ge1$.
\end{theorem}

\begin{theorem}[Randomised structures]\label{thm:lower-rand}
The conclusion of \cref{thm:lower} also holds for randomised structures with the following properties for every initial array and every operation
sequence, both fixed in advance: the expected preprocessing time is polynomial in $N$; the expected total time of the sequence is bounded as above with $U=N^{a}$ and $Q=N^{b}$; and each query is answered correctly with probability at least $2/3$. The constants in both time bounds do not depend on the array and the sequence.
\end{theorem}

The proofs use only sequences for which a polynomial bound on the length is known before preprocessing. So the bounds also apply to structures that are told a bound $T=N^{d}$ on the number of operations in advance, such as the one of \cref{thm:upper}, if they work for every fixed $d$ and the exponents of $N$ in their preprocessing, update and query times do not depend on $d$. An assignment is a deletion followed by an insertion, so they apply to lists with insertions and deletions as well.

In particular, under the conjecture, polylogarithmic updates force queries of time $n^{1-o(1)}$, and polylogarithmic queries force updates of time $n^{1-o(1)}$. So
at the two ends the simple solutions are optimal up to factors $n^{o(1)}$. For equal update and query time the lower bound is $n^{1/3-o(1)}$. This case is not new: Gawrychowski and Janczewski~\cite{GJ21lower} proved it for insertions and deletions. They add that trade-offs can be obtained as in the work of
Abboud and Dahlgaard~\cite{AD16} on planar graphs, but state none. The trade-off of~\cite{AD16} for unit weights is weaker than ours: it only says that $2a+b\ge1$ or $a+2b\ge1$. The array of~\cite{GJ21lower}, used with a rectangular matrix, gives
$2a+b\ge1$. This implies $a+2b\ge1$ if $a\le b$. For $a>b$ the inequality $a+2b\ge1$ is stronger, and for it we change the weights; the resulting array gives both inequalities. Between
$n^{1/3}$ and $n^{3/4}$ the balanced case is open.

\paragraph{Techniques.}
For the capped structure we store the elements in a tree ordered by value instead of position (equal values by decreasing position). Each node keeps, for its elements, a compact form
of the matrix of capped LIS lengths over all position intervals. When one element changes, only $O(\tau+1)$ points of this compact form change at each of
the $O(\log n)$ nodes on the path of its old key and on that of its new key. A query is then two dominance counts at the root. 

The split into short and long answers, with sampling for the long ones, is due to Karthik and Rahul~\cite{KR24} in the static case.
For answers above $\tau$, a random set of positions
contains, with high probability, an element of some optimal subsequence of every queried range. For each sampled position we maintain two arrays: the smaller elements to its left and the larger elements to its right. On these we need only suffix and prefix queries, for which we use a structure that cuts the array into blocks. With blocks of $k$ positions it takes $\tO(n/k+k)$ time for an assignment and $\tO(k)$ for a query; at $a=3/4$ we take $k\approx\sqrt n$, and both are $\tO(\sqrt n)$. The lower bounds come from a single array that encodes a
Boolean matrix and has length $O(CR\min(C,R))$ for $C$ rows and $R$ columns.

\paragraph{Related work.}
Exact dynamic LIS asks for the LIS of the whole array only. Chen, Chu and Pinsker~\cite{CCP13} gave an algorithm whose update time is about the length of the LIS. Kociumaka and Seddighin~\cite{KS21} gave the first exact algorithm whose update time is always sublinear, which is randomised and takes $\tO(n^{2/3})$ time. In December 2026 Akiba~\cite{Akiba26dynamic} published a deterministic
algorithm with worst-case time $O(\sqrt n\log^2 n)$ for insertions, deletions and substitutions. We had found a $\tO(\sqrt n)$ algorithm for assignments independently and use it inside our structure. Akiba's paper appeared first and has the better bound, and we claim no priority for
this part. Approximate dynamic LIS is much easier: Mitzenmacher and Seddighin~\cite{MS20} and Gawrychowski and
Janczewski~\cite{GJ21approx} maintain approximations, the latter in polylogarithmic time for constant precision.

For static arrays, Tiskin's semi-local string comparison~\cite{Tiskin} gives an index for range-LIS. Karthik and Rahul~\cite{KR24} study
range-LIS and variants with rectangular ranges, and di Gravina and Di Gregorio~\cite{dGdG26}, Korogi~\cite{Korogi26} and Akiba~\cite{Akiba26range} give further static
results. None of these handles a sequence of updates to the array. Dynamic string alignment~\cite{CKM20}, applied to the array and the sorted sequence of its distinct values, takes $\tO(n)$ time per update, which is no better than rebuilding. Some bounds follow by rebuilding a static index after every $B$ updates. Di Gravina and Di Gregorio~\cite{dGdG26} compute the LIS of a concatenation of subarrays in time about the number of subarrays times the answer. If it is stopped at length $\tau$, this gives updates in $\tO(n/B)$ amortised time and capped queries in $\tO(B(\tau+1))$ time, whereas \cref{thm:capped} has
polylogarithmic queries. If elements are only inserted, there is a better trade-off than that of \cref{thm:upper}. The index of Akiba~\cite{Akiba26range} returns the exact LIS of any rectangle of positions and values in $O(\log^*n)$ time after $n^{1+o(1)}$ preprocessing. Rebuild it after every $n^{1-a}$ insertions, and at query time combine the newer
elements by dynamic programming over all pairs of them, with one rectangle query for each pair. This takes amortised time $n^{a+o(1)}$ for an insertion and $n^{2-2a+o(1)}$ for a query, for $1/2<a\le1$. The same works if the positions that change before the next rebuild are known in advance. It fails when an element of the index is
deleted or changed unexpectedly, and this is the difficulty in \cref{thm:upper}. For arbitrary assignments and answers of arbitrary length, we are not aware of earlier work on exact range-LIS queries with both operations in sublinear time.

\paragraph{How this paper was made.}
The algorithms, the proofs, the formalisation and most of the text were produced by an AI system, Anthropic's Claude, directed by the author.
The search for related work was also done mostly by the AI system, last in December 2026.
\Cref{sec:formal} says which claims are checked by Lean and which are not.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Arrays, chains, duplicates.}
The array is $A[1..n]$. A position holds an integer or is \emph{empty}; a \emph{cell} is a non-empty position together with its value.
Empty positions never belong to a subsequence. We need them because an assignment first empties a position
and then fills it, and the structures in \cref{sec:pivots} hide some of the cells. Sequences are \emph{strictly} increasing, and values may repeat.
We give the cell at position $p$ the \emph{key} $(A[p],-p)$, and compare keys lexicographically. Distinct cells have distinct keys. For
positions $p<q$ we have
\[ \text{key of }p<\text{key of }q\iff A[p]<A[q], \]
because equal values give $-p>-q$. So a set of cells is a strictly increasing subsequence if and only if position and key
increase together along it. We call such a set a \emph{chain}. \Cref{sec:capped} uses only keys, so duplicates need no further care there. \Cref{pivots:sec-sqrt} works with values instead; a window of values is also a window of keys. From now on a set of cells is a set of points
in the plane, with distinct positions and distinct keys, and we write $x\prec y$ if $x$ has both the smaller position and the smaller key.

\paragraph{Model.}
We use a word RAM on which a position, a value, and every number polynomial in $n$ take $O(1)$ words. For \cref{thm:upper} we also assume this for numbers polynomial in $nT/\delta$, and that $a$ and $\delta$ are given as fractions of such numbers. All numbers stored by our
structures, apart from the values and a counter of the operations, are polynomial in $n$. Running times in the formalisation are counts of the steps that the algorithms take in
an explicit cost model, where a step pays for a constant number of word operations; \cref{sec:formal} describes it. An
\emph{amortised} bound $U$ means that any $m$ assignments after preprocessing take at most $mU$ time in total. This is stronger than the definition used for the lower bounds in \cref{sec:intro}, which allows additional terms for the initial array. We use $\Lg\ge\log_2 n$ for every logarithm. For a statement $P$, $[P]$ is $1$ if $P$ is true and $0$ otherwise. A uniform random integer below $m\le n$ is drawn in constant time.

\subsection{Window functions}\label{prelim:sec-windows}

For a set $D$ of cells and $0\le a\le b\le n$ let $H_D(a,b]$ be the largest size of a chain in $D$ with positions in $(a,b]$, that is, in
$\{a+1,\dots,b\}$. So $\LIS(A[l..r])=H_D(l-1,r]$ for the set $D$ of all cells.

\begin{definition}\label{prelim:def-window}
A \emph{window function} on $[0,n]$ assigns an integer $C(a,b]$ to all $0\le a\le b\le n$ such that $C(a,a]=0$ and
\begin{enumerate}[label=(\roman*),nosep]
\item\label{prelim:unit} $C(a-1,b]-C(a,b]\in\{0,1\}$ for $1\le a\le b$, and $C(a,b+1]-C(a,b]\in\{0,1\}$ for $b<n$;
\item\label{prelim:monge} (Monge property) $C(a,b]+C(a',b']\ \ge\ C(a,b']+C(a',b]$ for $a\le a'\le b\le b'$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{prelim:lem-monge}
For every set $D$ of cells and every $\tau\ge0$, both $H_D$ and $C_D=\min(\tau,H_D)$ are window functions.
\end{lemma}
\begin{proof}
Property \ref{prelim:unit} holds because one more position adds at most one cell to a chain, and a cap preserves it. For \ref{prelim:monge}, let $P=p_1\prec\dots\prec p_k$ be a longest chain in $(a,b']$ and
$Q=q_1\prec\dots\prec q_m$ a longest chain in $(a',b]$. We rearrange the cells of $P$ and $Q$, counted with multiplicity, into a chain $S$ in $(a,b]$ and a
chain $R$ in $(a',b']$; this proves the inequality for $H_D$.

Add a point $q_0$ at position $a'$ with key $-\infty$ and a point $q_{m+1}$ at position $b+\frac12$ with key $+\infty$. The
cells of $P$ that are $\prec q_i$ form a prefix $p_1,\dots,p_{f(i)}$ of $P$. We look for an index $i\in\{1,\dots,m+1\}$ such that $f(i)=k$ or $q_{i-1}\prec p_{f(i)+1}$. For such an $i$ the sequences
\[ S=p_1,\dots,p_{f(i)},q_i,\dots,q_m\qquad\text{and}\qquad R=q_1,\dots,q_{i-1},p_{f(i)+1},\dots,p_k \]
are chains. The cells of $S$ lie in $(a,b]$, since $p_{f(i)}\prec q_i$ has a position below $b+\frac12$. The cells of $R$ lie in $(a',b']$, since
$p_{f(i)+1}$ comes after $q_{i-1}$, whose position is at least $a'$.

Suppose there is no such $i$. Then $e_i=p_{f(i)+1}$ exists for every $i$, and $q_{i-1}\not\prec e_i\not\prec q_i$. We claim that for $1\le i\le m$ the
cell $e_i$ has a smaller position and a larger key than $q_i$. For $i=1$, $q_0\not\prec e_1$ says that the position of $e_1$ is at most $a'$, so it is smaller than that of $q_1$;
then $e_1\not\prec q_1$ says that its key is larger. For the step from $i$ to $i+1$, the key of $e_{i+1}$ is at least that of $e_i$, hence larger than that of
$q_i$. Since $q_i\not\prec e_{i+1}$, the position of $e_{i+1}$ is at most that of $q_i$, hence smaller than that of $q_{i+1}$, and $e_{i+1}\not\prec q_{i+1}$ gives
the larger key. Finally, by the same argument $e_{m+1}$ has a position of at most $b$ (for $m=0$: at most $a'\le b$). So $e_{m+1}\prec q_{m+1}$, a contradiction.

For $C_D$ let $x=H_D(a,b]$, $y=H_D(a',b']$, $z=H_D(a,b']$, $w=H_D(a',b]$. Then $x+y\ge z+w$ and $w\le x,y\le z$. If $x,y\ge\tau$, then
$\min(\tau,x)+\min(\tau,y)=2\tau$ and we are done. If exactly one of them, say $x$, is below $\tau$, the sum is $x+\tau\ge w+\tau$. If both are below $\tau$, it is $x+y\ge z+w$.
\end{proof}

The proof uses only the two orders of the cells. So the lemma also holds with positions and keys exchanged, for windows of keys; we use this in \cref{pivots:sec-sqrt}.

\subsection{The kernel of a window function}\label{prelim:sec-kernel}

A window function has $\Theta(n^2)$ values but is determined by $n$ points. Let $C$ be a window function on $[0,n]$. For $1\le s\le n$ let the \emph{death} of the row $s$ be
\[ \varphi(s)=\min\bigl(\{b\ge s: C(s-1,b]=C(s,b]\}\cup\{n+1\}\bigr), \]
and for $1\le r\le n$ let the \emph{match} of the column $r$ be
$\lambda(r)=\min\bigl(\{a<r: C(a,r]>C(a,r-1]\}\cup\{r\}\bigr)$. The points $(s,\varphi(s))$ are the \emph{kernel} of $C$. A column $r$ with $\lambda(r)=0$ is \emph{unmatched}.

For example, let $A=(2,1,3)$ and $C=H_D$. The deaths are $\varphi(1)=2$ and $\varphi(2)=\varphi(3)=4=n+1$: the cell with value $2$ stops being useful when the cell with value $1$ arrives. The
matches are $\lambda(1)=0$, $\lambda(2)=1$ and $\lambda(3)=0$. The rows $2$ and $3$ have a death larger than $3$, and indeed $\LIS(A)=2$.

\begin{lemma}\label{prelim:lem-kernel}
Let $C$ be a window function on $[0,n]$ and $0\le a\le b\le n$.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{prelim:mono} For $s\le b$: $\varphi(s)>b$ iff $C(s-1,b]=C(s,b]+1$. For $a<r$: $\lambda(r)\le a$ iff $C(a,r]=C(a,r-1]+1$.
\item\label{prelim:count} $C(a,b]=\#\{s\in(a,b]:\varphi(s)>b\}=\#\{r\in(a,b]:\lambda(r)\le a\}$.
\item\label{prelim:match} For $1\le s<r\le n$: $\varphi(s)=r$ iff $\lambda(r)=s$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{prelim:mono} By the Monge property for $s-1\le s\le b\le b+1$, if $C(s-1,b]=C(s,b]$ then $C(s-1,b+1]\le C(s,b+1]$, so equality holds from
$\varphi(s)$ on. By the Monge property for $a\le a+1\le r-1\le r$, if $C(a,r]>C(a,r-1]$ then the same holds for $a+1$. \ref{prelim:count} Sum
\ref{prelim:mono} over the rows $s=a+1,\dots,b$, or over the columns $r=a+1,\dots,b$, and use $C(b,b]=C(a,a]=0$. \ref{prelim:match} Let
$\delta_a=C(a,r]-C(a,r-1]$. By \ref{prelim:mono}, $\lambda(r)=s$ iff $\delta_s-\delta_{s-1}=1$. This difference equals
\[ \bigl(C(s-1,r-1]-C(s,r-1]\bigr)-\bigl(C(s-1,r]-C(s,r]\bigr), \]
where both brackets are $0$ or $1$. It is $1$ iff the first is $1$ and the second is $0$, that is, iff $\varphi(s)=r$.
\end{proof}

If position $s$ has no cell of $D$, then $\varphi(s)=s$ for $C=C_D$. Such points need not be stored. A \emph{dominance count} is the number of points $(s,\varphi(s))$ in a quadrant $s>a$, $\varphi(s)>b$. For all $a\le b$,
\begin{equation}\label{prelim:eq-two-counts}
C(a,b]=\#\{s>a:\varphi(s)>b\}-\#\{s>b:\varphi(s)>b\},
\end{equation}
where both counts may be restricted to the rows with $\varphi(s)>s$: this removes the same rows, all $>b$, from both. So a window is two dominance counts.
For $H_D$ the kernel is, up to the choice of coordinates, the \emph{seaweed} representation of semi-local LIS due to Tiskin~\cite{Tiskin}; Monge matrices that are described by few points are also the subject of~\cite{GGK25}. The cap does not make the kernel small: for $A=(1,\dots,n)$ and $\tau=1$ it still has $n$ points. What is at most $\tau$ is the number of points with $s\le K<\varphi(s)$, for every cut $K$. What we need beyond this is the capped version and its behaviour under updates.

We shall use two known tools on static data. Both are due to Tiskin~\cite{Tiskin} in this or a stronger form, and our formalisation contains its own proofs (on how their steps are counted, see \cref{sec:formal}).

\begin{lemma}[Static range-LIS]\label{prelim:lem-static}
For an array with $m\le n$ positions one can build in $O(m\Lg^2)$ time a structure that returns the LIS of any subarray in $O(\Lg^2)$ time. With a wavelet tree for the dominance counts, which is built within the same time, a query takes $O(\Lg)$ time.
\end{lemma}

\begin{lemma}[Product of kernels]\label{prelim:lem-product}
Given integers $\lambda_1,\dots,\lambda_q$ and $D_1,\dots,D_q$ between $0$ and $n+1$, with $q\le n$, one can build in $O((q+1)\Lg)$ time a structure that returns
\[ E(a,b)=\max_{0\le j\le q}\ \sum_{i\le j}\bigl([D_i\le b]-[\lambda_i>a]\bigr) \]
for any $a,b$ in $O(\Lg^2)$ time.
\end{lemma}
\begin{proof}[Idea of the proof]
We have $E(a,b)=\#\{i:D_i\le b\}-\min_j\bigl(\#\{i\le j:\lambda_i>a\}+\#\{i>j:D_i\le b\}\bigr)$. Break ties among the $\lambda_i$ and among the $D_i$ by the index. Then the two
counts are dominance counts in two partial permutation matrices with at most $q$ points. Their $(\min,+)$ product is again given by dominance counts in a partial permutation
matrix, and Tiskin's divide and conquer computes that matrix in $O(q\log q)$ time. We store its points in a merge-sort tree.
\end{proof}

\section{Capped range-LIS}\label{sec:capped}

In this section we prove \cref{thm:capped}. The cap $\tau\ge0$ is fixed, and $C_D=\min(\tau,H_D)$ as in \cref{prelim:lem-monge}. By~\eqref{prelim:eq-two-counts} it is
enough to maintain the kernel of $C_D$ for the set $D$ of all cells. Without the cap this would be too slow: in the array
$k{+}1,\dots,2k,\,3k,\,1,\dots,k$, emptying the position of $3k$ moves the deaths of all $k$ rows before it. With the cap, only $\tau+1$ rows can change. The work is in finding them.

\subsection{The structure}\label{capped:sec-structure}

As no answer exceeds $n$, we may assume $\tau\le n$. We keep the array and a binary tree whose leaves are the cells in the order of their \emph{keys} (value first, then decreasing position). A node $v$ stands for the set $D_v$ of
the cells below it. It stores
\begin{itemize}[nosep]
\item the kernel of $C_{D_v}$, a window function of \emph{positions}: the points $(s,\varphi(s))$ with $\varphi(s)>s$, at most one for each cell of $D_v$;
\item the list of the unmatched columns of $C_{D_v}$. By \cref{prelim:lem-kernel}\ref{prelim:count} there are $C_{D_v}(0,n]\le\tau$ of them;
\item a key $\kappa$ that separates the cells below its two children (keys at most $\kappa$ go to the left, larger ones to the right; $\kappa$ stays the same until the node is built again), and two counters for balancing (\cref{capped:sec-balance}).
\end{itemize}
Splitting by keys and measuring by positions is what makes queries fast. The root alone answers a query, with one window. A tree over the positions would have to combine
$O(\log n)$ nodes for each query.

\paragraph{Storing the points.} The rows are positions, so they come from the fixed set $\{1,\dots,n\}$. We store the points of one node in a second binary tree, which halves the interval $\{1,\dots,n\}$ at
every level and in which only parts that have had a point are present. Each of its nodes keeps a balanced search tree, with subtree sizes, of the pairs $(\varphi(s),s)$ of its rows; several rows may have the death $n+1$. The death of a given row is read at its leaf. A dominance count $\#\{s>a:\varphi(s)>b\}$, an insertion and a deletion of a point each visit
$O(\Lg)$ nodes with one search per node, so they take $O(\Lg^2)$ time in the worst case. No rebalancing over the rows is needed. By~\eqref{prelim:eq-two-counts} a window $C_{D_v}(a,b]$ takes $O(\Lg^2)$ time.
The rows $s\le K$ with $\varphi(s)>K$ can be listed in $O((q+1)\Lg^2)$ time if there are $q$ of them: $\{1,\dots,K\}$ consists of $O(\Lg)$ nodes, and each lists its pairs with $\varphi(s)>K$ from its search tree.

\paragraph{Query.} The answer to $(l,r)$ is $C_D(l-1,r]$ at the root, in $O(\Lg^2)$ worst-case time.

\subsection{One phase at one node}\label{capped:sec-phase}

An assignment $A[x]:=y$ consists of at most two \emph{phases}: the old cell at $x$ is removed, and then the new one is inserted. In a phase, exactly one cell, at position $k$, is removed or inserted. It affects only the nodes on one path from the root to a leaf. We handle them from the leaf upwards. At the leaf the kernel is computed directly. Let $v$ be an inner
node on the path, with children $c$ (lower keys) and $u$ (upper keys). We know the kernels of $c$ and $u$ after the phase and the kernel of $v$ before it. Write $C$ for
the function $C_{D_v}$ before the phase, $C'$ after it, and $F$, $G$ for the functions of $c$ and $u$ after it. Let $\varphi,\lambda$ belong to $C$ and $\varphi',\lambda'$ to
$C'$, and put $K=k-1$.

\begin{lemma}[Few changes]\label{capped:lem-few}
Let $R=\{s<k:\varphi(s)\ge k\}$. Then $|R|\le\tau$, and:
\begin{enumerate}[label=(\alph*),nosep]
\item\label{capped:rows} if $\varphi'(s)\ne\varphi(s)$, then $s=k$, or $s\in R$ and $\varphi'(s)\ge k$;
\item\label{capped:cols} if the column $r$ is unmatched in $C'$, then $r=k$, or $r$ is unmatched in $C$, or $r=\varphi(s)$ for some $s\in R\cup\{k\}$.
\end{enumerate}
So at most $\tau+1$ points of the kernel change, and there are at most $2\tau+2$ candidates for the unmatched columns.
\end{lemma}
\begin{proof}
By \cref{prelim:lem-kernel}\ref{prelim:count}, $|R|=\#\{s\le K:\varphi(s)>K\}=C(0,K]\le\tau$. A window $(a,b]$ without $k$, that is, with $b<k$ or $a\ge k$, has the same
value in $C$ and $C'$.

\ref{capped:rows} The death of $s$ is determined by the values at the windows $(s-1,b]$ and $(s,b]$ for $b\ge s$. If $s>k$, none of them contains $k$, so the death
does not change. If $s<k$, they do not contain $k$ as long as $b<k$. So if one of $\varphi(s),\varphi'(s)$ is less than $k$, then they are equal.

\ref{capped:cols} Let $\lambda'(r)=0$. If $r<k$, then $\lambda'(r)$ is determined by windows without $k$ and $\lambda(r)=0$. Let $r>k$. By
\cref{prelim:lem-kernel}\ref{prelim:mono}, whether $\lambda(r)\le k$ depends only on the windows $(k,r]$ and $(k,r-1]$, which do not contain $k$. So $\lambda(r)\le k$. If
$\lambda(r)=s\ge1$, then $\varphi(s)=r>k\ge s$ by \cref{prelim:lem-kernel}\ref{prelim:match}, hence $s\in R\cup\{k\}$. The candidates are $k$, $\varphi(s)$ for $s\in R\cup\{k\}$, and at most $\tau$ old unmatched columns.
\end{proof}

By the lemma it suffices to evaluate $C'$ fast at any window: a new death $\varphi'(s)$, for $s\in R\cup\{k\}$, is the least $b\ge k$ with
$C'(s-1,b]=C'(s,b]$, or $n+1$, and by \cref{prelim:lem-kernel}\ref{prelim:mono} a binary search finds it. A candidate column $r$ is tested by comparing
$C'(0,r-1]$ with $C'(0,r]$. If the window does not contain $k$, then $C'(a,b]=C(a,b]$ is read from the old kernel of $v$. Otherwise $a\le K<b$, and we use the children.

\begin{lemma}\label{capped:lem-split}
$C'(a,b]=\min\bigl(\tau,\ \max_{a\le m\le b}\,(F(a,m]+G(m,b])\bigr)$ for all $a\le b$.
\end{lemma}
\begin{proof}
Along a chain the keys increase with the positions, and every key below $c$ is smaller than every key below $u$. So a chain in $(a,b]$ consists of cells of $c$ in $(a,m]$ followed by cells of $u$
in $(m,b]$ for some $m$, and any two such chains can be joined. Capping the two terms at $\tau$ does not change the right-hand side.
\end{proof}

The maximum has too many terms to be computed directly. For windows across the cut $K$ it has a compact form. We treat the split points $m\ge K$ and $m\le K$ separately.

The idea is as follows; see \cref{fig:tree}. Let the split point $m$ move from $K$ to the right. Then $F(a,m]$ grows only at the few columns $r_1<r_2<\cdots$ of $F$ whose match is at most $K$, and $G(m,b]$ can only shrink. So only $K$ and the $r_j$
matter as split points. Suppose first that $a=K$, where all these columns count. Splitting at $r_j$ then gives $j+G(r_j,b]$. The number $D_j$ below is the first right end $b$ for which this beats all earlier split points, and by the Monge property it does so for all larger $b$, too. So
the maximum is determined by how many of the $D_j$ are at most $b$. For $a<K$ a column with match larger than $a$ does not count, which is corrected by the terms with $\lambda_i$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,
  dot/.style={circle,fill=black,inner sep=0pt,minimum size=3.2pt},
  box/.style={circle,draw,inner sep=0pt,minimum size=14pt},
  arc/.style={black!45},
  zone/.style={blue!65!black,line width=1.1pt}]
\fill[black!10] (6.00,-0.95) rectangle (6.40,4.51);
\draw[dashed,line width=0.7pt] (5.81,-0.95) -- (5.81,4.61);
\node[above left,inner sep=1pt] at (5.93,4.63) {cut $K=k-1$};
\node[above right,inner sep=1pt] at (6.08,4.63) {changed position $k$};
\draw (0.00,2.75) -- (11.62,2.75);
\draw (0.00,2.82) -- (0.00,2.68);
\draw (11.62,2.82) -- (11.62,2.68);
\draw[arc] (2.33,2.75) .. controls +(0.15,-0.35) and +(-0.15,-0.35) .. (3.10,2.75);
\draw[arc] (3.10,2.75) .. controls +(0.15,-0.55) and +(-0.15,-0.55) .. (5.42,2.75);
\draw[arc] (6.20,2.75) .. controls +(0.15,-0.35) and +(-0.15,-0.35) .. (6.98,2.75);
\draw[arc] (6.98,2.75) .. controls +(0.15,-0.85) and +(-0.15,-0.85) .. (11.62,2.75);
\draw[arc] (10.85,2.75) .. controls +(0.15,-0.35) and +(-0.15,-0.35) .. (11.62,2.75);
\draw[zone] (0.78,2.75) .. controls +(0.15,-0.95) and +(-0.15,-0.95) .. (11.62,2.75);
\draw[zone] (5.42,2.75) .. controls +(0.15,-0.95) and +(-0.15,-0.95) .. (10.85,2.75);
\node[dot] at (0.78,3.34) {};
\node[dot] at (2.33,4.36) {};
\node[dot] at (3.10,4.02) {};
\node[dot] at (5.42,3.85) {};
\node[dot,minimum size=5pt] at (6.20,4.19) {};
\node[dot] at (6.98,3.51) {};
\node[dot] at (10.85,3.68) {};
\draw (0.00,0) -- (11.62,0);
\draw (0.00,0.07) -- (0.00,-0.07);
\draw (11.62,0.07) -- (11.62,-0.07);
\draw[arc] (1.55,0) .. controls +(0.15,-0.55) and +(-0.15,-0.55) .. (3.88,0);
\draw[arc] (7.75,0) .. controls +(0.15,-0.75) and +(-0.15,-0.75) .. (11.62,0);
\draw[arc] (8.53,0) .. controls +(0.15,-0.35) and +(-0.15,-0.35) .. (9.30,0);
\draw[arc] (9.30,0) .. controls +(0.15,-0.55) and +(-0.15,-0.55) .. (11.62,0);
\draw[arc] (10.08,0) .. controls +(0.15,-0.45) and +(-0.15,-0.45) .. (11.62,0);
\draw[zone] (4.65,0) .. controls +(0.15,-0.65) and +(-0.15,-0.65) .. (7.75,0);
\draw[zone] (0.00,0) .. controls +(0.15,-0.95) and +(-0.15,-0.95) .. (8.53,0);
\draw[zone] (3.88,0) .. controls +(0.15,-0.95) and +(-0.15,-0.95) .. (10.08,0);
\node[dot] at (1.55,1.10) {};
\node[dot] at (3.88,0.76) {};
\node[dot] at (4.65,1.44) {};
\node[dot] at (7.75,0.93) {};
\node[dot] at (8.53,1.27) {};
\node[dot] at (9.30,0.59) {};
\node[dot] at (10.08,1.61) {};
\draw[zone,line width=0.5pt] (7.75,0) -- (7.75,0.93); \node[right,inner sep=1.5pt] at (7.75,0.20) {$r_1$};
\node[above right,inner sep=1.5pt] at (4.65,0.02) {$\lambda_1$};
\draw[zone,line width=0.5pt] (8.53,0) -- (8.53,1.27); \node[right,inner sep=1.5pt] at (8.53,0.20) {$r_2$};
\draw[zone,line width=0.5pt] (10.08,0) -- (10.08,1.61); \node[right,inner sep=1.5pt] at (10.08,0.20) {$r_3$};
\node[above right,inner sep=1.5pt] at (3.88,0.02) {$\lambda_3$};
\draw[zone,line width=0.5pt] (0.78,2.75) -- (0.78,3.34); \node[right,inner sep=1.5pt] at (0.78,2.95) {};
\draw[zone,line width=0.5pt] (5.42,2.75) -- (5.42,3.85); \node[right,inner sep=1.5pt] at (5.42,2.95) {};
\node[above right,inner sep=1.5pt] at (0,0.02) {$\lambda_2=0$};
\node[left,inner sep=2pt] at (0,0) {$0$}; \node[right,inner sep=2pt] at (11.62,0) {$n+1$};
\node[left,inner sep=2pt] at (0,2.75) {$0$}; \node[right,inner sep=2pt] at (11.62,2.75) {$n+1$};
\node[box] (v) at (-2.6,1.98) {$v$}; \node[box] (u) at (-1.4,3.40) {$u$}; \node[box] (c) at (-1.4,1.00) {$c$};
\draw (v)--(u) (v)--(c);
\node[above,align=center,inner sep=2pt] at (u.north) {upper keys\\kernel of $G$}; \node[below,align=center,inner sep=2pt] at (c.south) {lower keys\\kernel of $F$};
\end{tikzpicture}
\caption{One phase at a node $v$ (computed for $n=14$, $\tau=3$): positions run from left to right and keys upwards, dots are cells, and arcs join each row $s$ to its death. The column $r_2$ is unmatched, and its arc starts at $0$; the arcs of the other unmatched columns are not drawn.
When the split point $m$ moves from the cut $K$ to the right, $G(m,b]$ never grows, and $F(a,m]$ grows only at the columns $r_i$ of \cref{capped:lem-zone}, whose arcs (thick) cross the cut; there are $F(K,n]\le\tau$ of them, so with $K$ itself at most $\tau+1$ split points have to be tested.
To the left of the cut, the same holds by symmetry, with the $G(0,K]\le\tau$ thick arcs of $u$.}
\label{fig:tree}
\end{figure}

\begin{lemma}[Zone identity]\label{capped:lem-zone}
Let $F,G$ be window functions on $[0,n]$ and $0\le K\le n$. Let $r_1<\dots<r_q$ be the columns $r>K$ of $F$ with match at most $K$, and let $\lambda_i\le K$ be the match of
$r_i$. For $j=1,\dots,q$ in this order let $D_j$ be the least $b\in[r_j,n]$ with
\begin{equation}\label{capped:eq-locate}
 j+G(r_j,b]\;>\;G(K,b]+\#\{i<j:D_i\le b\},
\end{equation}
or $n+1$ if there is none. If~\eqref{capped:eq-locate} holds for some $b\in[r_j,n)$, it holds for $b+1$. For all $a\le K\le b$,
\begin{equation}\label{capped:eq-zone}
 \max_{K\le m\le b}\bigl(F(a,m]+G(m,b]\bigr)=F(a,K]+G(K,b]+\max_{0\le j\le q}\sum_{i\le j}\bigl([D_i\le b]-[\lambda_i>a]\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Put $r_0=K$ and $g(j)=\#\{i\le j:\lambda_i\le a\}$. By \cref{prelim:lem-kernel}\ref{prelim:count}, $F(a,m]-F(a,K]$ is the number of columns $r\in(K,m]$ with match at most $a$. As $a\le K$, these are among the $r_i$. So the
first term changes only when $m$ reaches an $r_j$, while $G(m,b]$ does not increase with $m$. Hence the left side of~\eqref{capped:eq-zone} is $F(a,K]+M$ with
\[ M=\max_{j:\,r_j\le b}\bigl(g(j)+G(r_j,b]\bigr). \]
For $b\ge K$ let $G_j(b)=\max\{\,i+G(r_i,b]: 0\le i\le j,\ r_i\le b\,\}$. We claim that
\begin{equation}\label{capped:eq-m}
 M=\max_{0\le j\le q}\bigl(g(j)-j+G_j(b)\bigr).
\end{equation}
The function $g(j)-j$ does not increase with $j$. So for $i\le j$ with $r_i\le b$ we have $g(j)-j+i+G(r_i,b]\le g(i)+G(r_i,b]\le M$, which gives ``$\ge$''. The choice $i=j$ gives ``$\le$''.

Next we show by induction on $j$ that~\eqref{capped:eq-locate} is monotone in $b$ and that
\begin{equation}\label{capped:eq-gj}
 G_j(b)=G(K,b]+\#\{i\le j:D_i\le b\}\qquad\text{for all }b\ge K.
\end{equation}
For $j=0$ this is the definition. Let $j\ge1$. If $b<r_j$, then $G_j(b)=G_{j-1}(b)$ and $D_j\ge r_j>b$. Let $b\ge r_j$. Then
$G_j(b)=\max(G_{j-1}(b),\,j+G(r_j,b])$, and $j+G(r_j,b]\le 1+(j-1)+G(r_{j-1},b]\le 1+G_{j-1}(b)$. So $G_j(b)-G_{j-1}(b)$ is $0$ or $1$, and it is $1$ iff
$j+G(r_j,b]>G_{j-1}(b)$. By induction this is condition~\eqref{capped:eq-locate}. The condition says that $j+G(r_j,b]>i+G(r_i,b]$ for all $i<j$. By the Monge property for
$r_i\le r_j\le b\le b+1$, the left side grows by at least as much as the right side when $b$ becomes $b+1$, so the condition stays true. Hence it holds iff $b\ge D_j$, which proves~\eqref{capped:eq-gj}.

Finally, $g(j)-j=-\#\{i\le j:\lambda_i>a\}$. Insert this and~\eqref{capped:eq-gj} into~\eqref{capped:eq-m}.
\end{proof}

\paragraph{The other side of the cut.} For the split points $m\le K$ we reverse the positions. For a window function $X$ let $X^{\mathrm{r}}(a,b]=X(n-b,n-a]$, which is again a window
function. Then
\[ \max_{a\le m\le K}\bigl(F(a,m]+G(m,b]\bigr)=\max_{n-K\le m\le n-a}\bigl(G^{\mathrm r}(n-b,m]+F^{\mathrm r}(m,n-a]\bigr), \]
and \cref{capped:lem-zone} applies to $G^{\mathrm r},F^{\mathrm r}$ with the cut $n-K$. A row $s$ of $G$ with death $\varphi$ is the column $n+1-s$ of
$G^{\mathrm r}$ with match $n+1-\varphi$. So the columns that the lemma needs come from the rows $s\le K$ of $G$ with death larger than $K$.

\paragraph{The algorithm at a node.} Let $E_1$ and $E_2$ be the last terms of~\eqref{capped:eq-zone} for the two sides. Then for $a\le K<b$
\begin{equation}\label{capped:eq-new}
 C'(a,b]=\min\bigl(\tau,\ F(a,K]+G(K,b]+\max(E_1(a,b),\,E_2(n-b,n-a))\bigr).
\end{equation}
\begin{enumerate}[nosep]
\item List the columns $r_i$ of $F$ and their matches $\lambda_i$. They are the deaths $\varphi_F(s)\le n$ of the rows $s\le K$ with $\varphi_F(s)>K$, with match $s$, and the unmatched columns larger than $K$, with match $0$. There are $q=F(K,n]\le\tau$ of them. Sort them by $r_i$.
\item Find $D_1,\dots,D_q$ one after the other by binary search with~\eqref{capped:eq-locate}. The $D_i\le n$ found so far are kept, as pairs $(D_i,i)$, in a search tree with subtree sizes. Build the structure of \cref{prelim:lem-product} for $E_1$.
\item Do the same for the other side, for $E_2$. In the reversed kernel of $G$, the columns are $n+1-s$ with match $n+1-\varphi_G(s)$, for the $G(0,K]\le\tau$ rows $s\le K$ with $\varphi_G(s)>K$. Here the rows with $\varphi_G(s)=n+1$ are included; they give the match $0$.
\item Compute the deaths $\varphi'(s)$ for $s\in R\cup\{k\}$ by binary search and test the candidates for unmatched columns (without repetitions, and without $n+1$), using~\eqref{capped:eq-new} for the windows that contain $k$ and the old kernel of $v$ for the others. Then change the list of unmatched columns and the stored points.
\end{enumerate}

\begin{lemma}\label{capped:lem-node}
The kernel of $v$ after the phase is computed correctly in $O((\tau+1)\Lg^3)$ time.
\end{lemma}
\begin{proof}
Correctness is \cref{capped:lem-few,capped:lem-split,capped:lem-zone}. For the time, listing and sorting take $O((\tau+1)\Lg^2)$. Each $D_j$ needs $O(\Lg)$ probes of~\eqref{capped:eq-locate}, and a probe
takes two windows of one child and a rank among the earlier $D_i$, so $O(\Lg^2)$. The two structures for $E_1,E_2$ take $O((\tau+1)\Lg)$ to build. By~\eqref{capped:eq-new} one value of $C'$ takes $O(\Lg^2)$. There are
$O(\tau+1)$ binary searches with $O(\Lg)$ such values each, and $O(\tau+1)$ column tests. Changing $O(\tau+1)$ points takes $O((\tau+1)\Lg^2)$.
\end{proof}

\subsection{Rebuilding a subtree}\label{capped:sec-rebuild}

\begin{lemma}\label{capped:lem-build}
From $m$ cells sorted by key, $1\le m\le n$, a tree of depth $O(\log m+1)$ with all its kernels can be made in $O(m\Lg^4)$ time. For $m=0$ the tree is one empty leaf.
\end{lemma}
\begin{proof}
Halve the list at every level. Consider one node with $m'$ cells. Sort them by position and build the structure of \cref{prelim:lem-static} on their values. Every window of $C_{D_v}$ is a range of this sequence, so it takes one query, capped
at $\tau$. Each of the $m'$ deaths is a binary search with $O(\Lg)$ windows of $O(\Lg^2)$ time, and each of the $m'$ columns that hold a cell of $D_v$ is tested with two windows. No other column is unmatched, since a position without a cell in $D_v$ adds nothing to any window that ends there. This is $O(m'\Lg^3)$ for the node, including the insertion of its points, and
$O(m\Lg^3)$ for each of the $O(\Lg)$ levels.
\end{proof}
The bound does not depend on $\tau$. Inserting the cells one by one with phases would cost a factor of about $\tau$ more.

\subsection{Balance}\label{capped:sec-balance}

Every inner node remembers the number $m\ge2$ of its cells when it was made and the number $c$ of phases that have passed through it since. A phase goes down from the root by key.
If it comes to an inner node with $4(c+1)>m$, it rebuilds this whole subtree from its cells after the phase, by \cref{capped:lem-build}, and does not go further down. If it reaches a leaf, it rebuilds the leaf (the result has at
most two cells). At every other node on the way it increases $c$ by one, and on the way back it computes the new kernel by \cref{capped:sec-phase}. A leaf that has lost its cell stays as an empty leaf.

\begin{lemma}\label{capped:lem-balance}
The depth is always $O(\Lg)$. A phase takes $O((\tau+1)\Lg^5)$ amortised time, and $O(n\Lg^4)$ time in the worst case.
\end{lemma}
\begin{proof}
\emph{Depth.} The weight of an inner node is $w=m+c$, and that of a leaf is $1$. A phase through a node increases its weight by at most one, also if the node is rebuilt, since the number of cells below a
node is at most its weight. At an inner node with counters $m,c$, each child had weight at most $\lceil m/2\rceil$ when the node was made, and at most $c$ phases have passed through it since. So the weight of a child is at most
$\frac{m+1}2+c$. We always have $4c\le m$, hence $c\le m-2$ (for $m\le3$ because then $c=0$), and this gives $\frac{m+1}2+c\le\frac34(m+c)$. So the weights shrink by a constant factor from level to level. At
the root the weight is $O(n)$.

\emph{Time.} The path has $O(\Lg)$ nodes, which cost $O((\tau+1)\Lg^3)$ each by \cref{capped:lem-node}. If a node with counters $m,c$ is rebuilt, then $m<4(c+1)$ and it has at most $m+c+1$ cells after the phase, so this costs $O((c+1)\Lg^4)$. (The number of leaves below a node, empty ones included, is at most its weight, by the same argument as for the cells: rebuilding a node below it makes at most one leaf more than there were, because every leaf had at most one cell and the phase adds at most one cell. So the cells are collected in $O(c+1)$ time.) We let every phase pay $O(\Lg^4)$ to every node on its path. The current phase and the $c$ phases before it pay for the rebuilding, and their payments to this node are used only once, because its counters and those of all nodes below it start
again. In total a phase pays $O((\tau+1)\Lg^4+\Lg^5)$. In the worst case, a phase costs one rebuilding of $O(n)$ cells and $O(\Lg)$ nodes on the way back. As $\tau\le n$, this is $O(n\Lg^4+n\Lg\cdot\Lg^3)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:capped}]
Preprocessing sorts the cells and makes the tree, in $O(n\Lg^4)$ time. An assignment is at most two phases. In addition, after every $\lfloor n/(\tau+1)\rfloor+1$ assignments we rebuild the whole structure from the array. This takes
$O(n\Lg^4)$ time, which is $O((\tau+1)\Lg^4)$ for each of these assignments. It serves only to bound the space: search trees and parts that have become empty are thrown away. With \cref{capped:lem-balance} we get the amortised bound
$O((\tau+1)\Lg^5)$ and the worst-case bound $O(n\Lg^4)$ for one assignment. Every kernel is correct, because it depends only on the set of cells below its node, and phases and rebuildings compute it for the
current set. So the root answers every query exactly.

For the space, consider the time spent on the last complete rebuilding and on the assignments since. Queries leave nothing behind in memory. At most $\lfloor n/(\tau+1)\rfloor$ assignments have followed it. So this time is
$O(n\Lg^4)+\frac n{\tau+1}\cdot O((\tau+1)\Lg^5)=O(n\Lg^5)$. Everything that is stored was written in this time. The amortised bound applies here because a complete rebuilding sets all counters to $0$.
\end{proof}

\Cref{thm:capped} is formalised, in the step model of \cref{sec:formal}, and so are the statements on kernels and zones that it rests on. We have not tried to reduce the powers of $\Lg$.

\section{From capped to exact answers}\label{sec:pivots}

The capped structure is exact when the answer is at most $\tau$. For longer answers we use random \emph{pivots}, as in the static algorithms of Karthik and Rahul~\cite{KR24}: a long subsequence is hit by a random
sample of positions, and a subsequence through a known position splits into two one-sided problems.

\subsection{The reduction}\label{pivots:sec-reduction}

Let $z$ be a position with a cell. For $l\le z\le r$ let
\begin{align*}
P_z(l)&=\text{LIS of the cells at positions } l,\dots,z-1 \text{ with values less than }A[z],\\
R_z(r)&=\text{LIS of the cells at positions } z+1,\dots,r \text{ with values larger than }A[z].
\end{align*}
The longest increasing subsequence of $A[l..r]$ that contains the cell at $z$ has length $P_z(l)+1+R_z(r)$. For a set $S$ of positions, the \emph{pivots}, we answer a query with
\begin{equation}\label{pivots:eq-answer}
\max\Bigl(\min(\tau,\LIS(A[l..r])),\ \max_{z}\ \bigl(P_z(l)+1+R_z(r)\bigr)\Bigr),
\end{equation}
where $z$ runs over the pivots in $[l,r]$ that have a cell.

\begin{lemma}\label{pivots:lem-reduction}
The value~\eqref{pivots:eq-answer} is never larger than $\LIS(A[l..r])$. It is exact if $\LIS(A[l..r])\le\tau$, or if $S$ contains a position of some longest increasing subsequence of $A[l..r]$.
\end{lemma}
\begin{proof}
Every term is the length of an increasing subsequence of $A[l..r]$ or at most that. In the two cases, the first term or the term of a pivot on that subsequence equals $\LIS(A[l..r])$.
\end{proof}

We draw $S$ uniformly among all sets of
\begin{equation}\label{pivots:eq-s}
 s=\min\Bigl(n,\ \Bigl\lceil\frac{n}{\tau+1}\ln\frac{nT}\delta\Bigr\rceil\Bigr)
\end{equation}
positions once, during preprocessing, and keep it for the whole run.

\begin{lemma}\label{pivots:lem-hit}
If $X$ is a set of at least $\tau+1$ positions that does not depend on $S$, then $\Pr[S\cap X=\emptyset]\le\delta/(nT)$.
\end{lemma}
\begin{proof}
For $s=n$ the probability is $0$. Otherwise it is
$\binom{n-|X|}{s}/\binom ns\le(1-\frac{|X|}n)^s\le e^{-s(\tau+1)/n}\le\frac{\delta}{nT}$.
\end{proof}

\subsection{Prefix queries for dynamic LIS}\label{pivots:sec-sqrt}

For every pivot we need a dynamic structure for $R_z(r)$, the LIS of a prefix, and one for $P_z(l)$. The latter is a prefix query as well, after reversing the positions and negating the values.

\begin{lemma}\label{pivots:lem-sqrt}
Let $1\le b\le n$. There is a deterministic structure for an array with $n$ positions, some of them empty, that performs an assignment in $O((\frac nb+b)\Lg^3)$ time and returns $\LIS(A[1..r])$ for any $r$ in
$O(b\Lg)$ time, both in the worst case. Preprocessing takes $O(n\Lg^2)$ time.
\end{lemma}

With $b\approx\sqrt n$ this is a dynamic LIS structure with update time $\tO(\sqrt n)$. The same bound, with fewer logarithms, was published first by Akiba~\cite{Akiba26dynamic}; see \cref{sec:intro}. The best bound before that was $\tO(n^{2/3})$, by Kociumaka and Seddighin~\cite{KS21}. We describe our structure, because we need prefix queries and the block size $b$ as a
parameter.

\begin{remark}
The structure of~\cite{Akiba26dynamic} also cuts the array into blocks and stores the tails set (see below) at every block border. It could probably be extended to prefix queries and to other block sizes and then replace ours below. This would change only logarithmic factors.
We have not worked this out.
\end{remark}

\paragraph{Overview.} We store, at every block border, the LIS of the prefix as a function of the largest allowed value. One phase raises or lowers each of these functions by $1$ on a single interval of values.
We follow this interval from block to block and find its two ends in each block by binary search, without reading the block.

\paragraph{Tails sets.} Cut the positions into $\lceil n/b\rceil$ blocks of $b$ positions. For a set of cells and $j\ge1$ consider the smallest possible last value of an increasing subsequence of length $j$. These values form the \emph{tails set} $T$, and $g(v)=\#\{t\in T:t\le v\}$ is the LIS of the cells
with values at most $v$. Patience sorting computes $T$ by reading the cells in the order of their positions. For a value $w$ it replaces $T$ by
$\Phi_w(T)=(T\setminus\{\operatorname{succ}_T(w)\})\cup\{w\}$, where $\operatorname{succ}_T(w)=\min\{t\in T:t\ge w\}$, or $\infty$ if there is no such $t$ (then nothing is removed). Let $T_k$ be the tails set of the blocks $1,\dots,k$, and $g_k$ the function that belongs to it. We store every $T_k$, with $T_0=\emptyset$, as a balanced search tree with subtree sizes, so $g_k(v)$ takes $O(\Lg)$ time. We also keep the array and one balanced search tree of the pairs $(A[p],p)$ of all cells, which gives access to the values that occur. The trees $T_k$ are persistent, that is, an operation copies the nodes on its path, so they can share nodes.

A prefix query for $r$ takes $k=\lfloor r/b\rfloor$, applies $\Phi_w$ to $T_k$ for the fewer than $b$ cells in $(kb,r]$, and returns the size of the result, in $O(b\Lg)$ time. The stored trees are not changed, and the copied nodes are discarded.

\paragraph{One change.} An assignment again consists of at most two phases: the position is emptied, and then it is filled. In one phase, compare the array $\hat A$ in which the position $x$ has a cell with the array $A$
in which it is empty. We mark everything that belongs to $\hat A$ with a hat.

\begin{lemma}\label{pivots:lem-interval}
For every prefix, either $\hat T=T$ or $\hat T=(T\setminus\{\beta\})\cup\{\alpha\}$ with $\alpha<\beta$, $\alpha\notin T$ and $\beta\in T\cup\{\infty\}$. In the second case $\hat g(v)=g(v)+1$ for $\alpha\le v<\beta$ and $\hat g(v)=g(v)$ for all other $v$.
\end{lemma}
\begin{proof}
Before position $x$ the sets are equal. At $x$ we have $\hat T=\Phi_y(T)$ for the value $y$ of the cell, which is of the stated form with $\alpha=y$ and $\beta=\operatorname{succ}_T(y)$, or equal to $T$ if $y\in T$. We show that applying $\Phi_w$ to both sets keeps the form. If the sets are equal this is clear. Otherwise let $t=\operatorname{succ}_T(w)$.
\begin{itemize}[nosep]
\item $w>\beta$: the sets agree above $w$, and the same element is replaced in both. The pair $(\alpha,\beta)$ remains.
\item $\alpha<w\le\beta$. Then $t\le\beta$. If $t<\beta$, or if $t=\beta=\infty$, then $t$ is the successor in both sets and the pair remains. If $t=\beta<\infty$, the successor in $\hat T$ is the next element $\beta'$ of $T$ after $\beta$, or $\infty$. The new pair is $(\alpha,\beta')$.
\item $w\le\alpha$. If $t<\alpha$, the pair remains. Otherwise $t>\alpha$, because $\alpha\notin T$, and the successor in $\hat T$ is $\alpha$. So the results are $(T\setminus\{\beta\})\cup\{w\}$ and $(T\setminus\{t\})\cup\{w\}$, where $t\le\beta$. They are equal if $t=\beta$, and otherwise the new pair is $(t,\beta)$.\qedhere
\end{itemize}
\end{proof}

So a phase changes every $T_k$ by at most one insertion and one deletion. If $x$ is in block $k_0$, then nothing changes for $k<k_0$, and we find the pair $(\alpha_{k_0},\beta_{k_0})$ by running patience sorting on the old and on the new content of the block side by side, starting from $T_{k_0-1}$, in $O(b\Lg)$ time. The case distinction in the proof of
\cref{pivots:lem-interval} updates the pair after each cell, so the two resulting sets need not be compared. (Here $T$ always belongs to the content without the cell $x$, also if the phase empties $x$.) For the later blocks we compute $(\alpha_k,\beta_k)$ from $(\alpha_{k-1},\beta_{k-1})$ without reading the block. If $\hat T_k=T_k$ for some $k$, then the same holds for all later $k$, and there are no more pairs.

\paragraph{The next pair.} Let $M_k(u,v]$ be the LIS of the cells of block $k$ with values in $(u,v]$. Splitting a subsequence at the border of block $k$ gives
\begin{equation}\label{pivots:eq-compose}
 g_k(v)=\max_{u\le v}\bigl(g_{k-1}(u)+M_k(u,v]\bigr),
\end{equation}
where $u$ may be $-\infty$. The same holds with hats for $k>k_0$, with the same $M_k$. Let $I=[\alpha_{k-1},\beta_{k-1})$ be the interval on which $\hat g_{k-1}=g_{k-1}+1$.

\begin{lemma}\label{pivots:lem-locate}
Let $k>k_0$. We have $\hat g_k(v)=g_k(v)+1$ if and only if
\begin{equation}\label{pivots:eq-tests}
 \max_{u\le v,\,u<\alpha_{k-1}}\bigl(g_{k-1}(u)+M_k(u,v]\bigr)<\hat g_k(v)\quad\text{and}\quad\max_{\beta_{k-1}\le u\le v}\bigl(g_{k-1}(u)+M_k(u,v]\bigr)<\hat g_k(v).
\end{equation}
If the first condition holds for $v$, it holds for all larger values. If the second one holds for $v$, it holds for all smaller values. (The maximum of the empty set is $-\infty$.)
\end{lemma}
\begin{proof}
Here $u$ and $v$ are integers, or $u=-\infty$. Let $\psi(u,v)=\hat g_{k-1}(u)+M_k(u,v]$, so that $\hat g_k(v)=\max_{u\le v}\psi(u,v)$. By~\eqref{pivots:eq-compose}, $g_k(v)$ is the maximum of $\psi(u,v)-[u\in I]$. This is $\hat g_k(v)-1$ iff every $u$ that attains the maximum of $\psi(\cdot,v)$ lies in $I$. Outside $I$ we have $\hat g_{k-1}=g_{k-1}$, so this is~\eqref{pivots:eq-tests}.

For the monotonicity it suffices that the least and the greatest $u$ that attain the maximum of $\psi(\cdot,v)$ do not decrease when $v$ grows. (A least one exists: below the smallest value in the array, $\psi(\cdot,v)$
is constant, so if a maximum is attained there, it is attained at $-\infty$.) Let $v<v'$, let $u$ attain the maximum at $v$ and $u'$ at $v'$, and suppose $u'<u$. By \cref{prelim:lem-monge}, with
positions and keys exchanged, for $u'<u\le v<v'$,
\[ \psi(u',v)+\psi(u,v')\ \ge\ \psi(u',v')+\psi(u,v). \]
Since $\psi(u,v)\ge\psi(u',v)$ and $\psi(u',v')\ge\psi(u,v')$, we have equality everywhere. So $u'$ also attains the maximum at $v$, and $u$ at $v'$. If $u$ is the least one at $v$, or if $u'$ is the greatest one at $v'$, this is a contradiction.
\end{proof}

By \cref{pivots:lem-interval}, $\alpha_k$ is a value that occurs in the array (before or after the phase), and so is $\beta_k$ if it is finite. So we take for $\alpha_k$ the least value in the array that passes
the first test, and for $\beta_k$ the least one that fails the second test, or $\infty$. We find both by binary search in the tree of all values, which contains the old and the new value at $x$ during both phases; this takes $O(\Lg)$ tests. A further value in the tree does no harm, because the two tests are monotone in all $v$ and hold together only on $[\alpha_k,\beta_k)$. If there is no such $\alpha_k$, or if $\alpha_k\ge\beta_k$, then $\hat T_k=T_k$.

It remains to compute the numbers in~\eqref{pivots:eq-tests}. If the phase empties the position, the stored data belong to $\hat A$. So $\hat g_k(v)$ is read from them, and the two maxima as well, because $\hat g_{k-1}=g_{k-1}$ outside $I$. If the phase fills the position, the stored data belong to $A$, and
\[ \hat g_k(v)=\max\bigl(g_k(v),\ 1+\max_{u\in I,\,u\le v}(g_{k-1}(u)+M_k(u,v])\bigr). \]
All stored data are read before anything is changed. The restriction $u\le v$ is part of every such interval. So each test needs $O(1)$ values $g(v)$ and $O(1)$ maxima of $g_{k-1}(u)+M_k(u,v]$ over an interval of $u\le v$.

\paragraph{Maxima over an interval.} Order the cells of block $k$ by key. A value window is a range in this order, and its LIS is the LIS of the \emph{positions} in this range. So \cref{prelim:lem-static}, with a wavelet tree and the sorted list of the values of the block, gives $M_k(u,v]$ in $O(\Lg)$ time. For fixed
$v$, $M_k(u,v]$ changes only when $u$ reaches a value of the block, and $g_{k-1}$ does not decrease. So the maximum over an interval of $u$ is attained at its right end, which is tested separately, or at a \emph{candidate} $u=w-1$ for a value $w$ of the block. We keep the at most $b$ different candidates in a balanced binary tree, with $g_{k-1}(u)$ at the leaf of $u$. An inner node $\nu$ stores one threshold: the least $v$, at least the largest candidate below $\nu$, for which the best candidate below its right child is at least as good at $v$ as the best one below its left child. If this holds for some $v$, it holds for all larger
ones: by the Monge property, $M_k(u,v]$ grows by at least as much for a larger $u$. So the thresholds lead to the best candidate below a node in $O(\Lg)$ time. An interval of candidates that are at most $v$ consists of $O(\Lg)$ subtrees whose thresholds are all defined at $v$, so a maximum over an interval takes $O(\Lg^2)$ time. For fixed $u$,
$M_k(u,v]$ changes only when $v$ reaches a value of the block. So a threshold is the largest candidate below $\nu$, or a value of the block, or $\infty$, and a binary search over these at most $b+2$ numbers finds it. (Only values that are at least the largest candidate below $\nu$ are tried.) Each of the $O(\Lg)$ steps of the search goes down to the best candidate below each child and compares the two values of $g_{k-1}(u)+M_k(u,v]$, in $O(\Lg)$ time.

When $g_{k-1}$ changes by $\pm1$ on $[\alpha_{k-1},\beta_{k-1})$, this adds $\pm1$ to a contiguous range of candidates. A subtree that lies completely in the range gets a mark $\pm1$ at its root, and its thresholds stay correct. The marks at a node are added up, and $g_{k-1}(u)$ is the number at the leaf plus the marks on the path to it. An update that goes down through a node first moves the mark of this node to its two children. (So when a mark changes, there are no marks above it, and the mark is the difference between two values of $g_{k-1}(u)$ at different times, for any $u$ below. Hence all marks stay between $-n$ and $n$.) Only $O(\Lg)$ nodes on two paths get new thresholds. This is $O(\Lg^3)$ time per block. Building the tree of a block from scratch computes fewer than $b$ thresholds from the bottom up, in $O(b\Lg^2)$ time.

\begin{proof}[Proof of \cref{pivots:lem-sqrt}]
A phase first computes all pairs $(\alpha_k,\beta_k)$, for $k=k_0,\dots,k_1$, where $k_1$ is the last block with $\hat T_k\ne T_k$. Then it changes $T_k$ for these $k$. The candidate tree of a block depends on the function $g$ of the block \emph{before} it. So it is changed for the blocks $k_0+1,\dots,k_1+1$, as far as they exist, also for the block $k_1+1$, whose tails set does not change. Finally the structures of block $k_0$ are built again. If $\hat T_{k_0}=T_{k_0}$, there are no pairs, and only this last step is done. The new value at $x$ is added to the tree of values before the first phase, and the old one is removed after the second, unless the two are equal. The correctness follows from \cref{pivots:lem-interval,pivots:lem-locate}. For each later block, the two binary searches take $O(\Lg)$ tests of $O(\Lg^2)$ time,
and the changes take $O(\Lg^3)$. Block $k_0$ takes $O(b\Lg^2)$. In total this is $O((\frac nb+b)\Lg^3)$. Preprocessing runs patience sorting once and builds each block in $O(b\Lg^2)$ time. The bound for a prefix query was shown above.
\end{proof}

The formalisation proves \cref{pivots:lem-sqrt} for this algorithm, including the parts on candidate trees that we have only sketched.

\subsection{The whole structure}\label{pivots:sec-structure}

Let $3/4\le a\le1$, and put
\[ \tau=\lfloor n^a\rfloor,\qquad b=\lceil n^{2-2a}\rceil. \]
For the costs only the orders of magnitude of $\tau$, $b$ and $s$ matter. So with $L=\lfloor\log_2n\rfloor$ we can take the powers of two $\tau=2^{\lfloor aL\rfloor}$ and $b=\min(n,2^{\lceil(2-2a)(L+1)\rceil})$ instead, which are easy to compute. For \cref{pivots:lem-hit}, $s$ must be large enough for the rounded $\tau$; we can take $s=\min(n,\lceil nB/(\tau+1)\rceil)$, where $B\ge\ln(nT/\delta)$ is the number of
binary digits of $\lfloor nT/\delta\rfloor$. All this takes $O(\Lg\Lambda)$ time and changes the bounds below by constant factors.
We keep the capped structure of \cref{thm:capped} with the cap $\tau$. We draw $s$ pivots as in~\eqref{pivots:eq-s}. For each pivot $z$ with a cell we keep two instances of the structure of \cref{pivots:lem-sqrt} with block size $b$, both for $n$ positions: one contains the cells after $z$ with values larger than $A[z]$, the
other the cells before $z$ with values less than $A[z]$, reversed and negated. All other positions are empty in the instance. A pivot without a cell has no instances and is ignored until it is renewed with a cell. A query computes~\eqref{pivots:eq-answer}.

Let $i$ be the number of assignments so far, including the current one, $A[x]:=y$. After the assignment, a pivot $z$ is \emph{renewed}, that is, its two instances are built again from the current array, in two cases:
\begin{itemize}[nosep]
\item $z=x$. The value $A[z]$ decides which cells are in the instances, so they are out of date.
\item $z\equiv i\pmod b$. This happens to every pivot once in $b$ assignments. It is needed only for the space: the trees $T_k$ of an instance share nodes, and they share fewer and fewer of them as assignments accumulate.
\end{itemize}
(If $z$ has no cell now, its old instances are just discarded.) For every other pivot with instances, position $x$ belongs to one of the two. There it gets the value $y$ if $y$ passes the filter, and is emptied otherwise; in the left instance the position is reversed and the value negated. This is at most one assignment to each instance.

\paragraph{Costs without randomness.} Let $\Lambda=1+\ln(nT/\delta)$ as in \cref{thm:upper}. As $\tau+1>n^a$, we have $s\le n^{1-a}\Lambda$. Also $n/b\le n^{2a-1}$, and $b\le 2n^{2-2a}\le2n^{2a-1}$ because $a\ge3/4$. This is where the lower limit for $a$ comes from. For every sample and every sequence of operations we have the following bounds.
\begin{itemize}[nosep]
\item A query takes $O(\Lg^2+s\,b\Lg)=O(n^{3-3a}\Lg^2\Lambda)$ time.
\item The capped structure takes $O(n^a\Lg^5)$ amortised time per assignment.
\item The assignments to the instances of all pivots take $O\bigl(s(\frac nb+b)\Lg^3\bigr)=O(n^{1-a}\Lambda\cdot n^{2a-1}\Lg^3)=O(n^{a}\Lg^3\Lambda)$ time per assignment.
\item Renewing one pivot takes $O(n\Lg^2)$ time. So one assignment takes at most $O(n\Lg^4+s\,n\Lg^2)=O(n^{2-a}\Lg^4\Lambda)$ time besides the assignments to the instances, which are cheaper. This bound also holds for preprocessing.
\item Queries leave nothing behind in memory. So the space for a pivot is at most the time spent on it by its last renewal and the assignments since, which is
$O(n\Lg^2+b(\frac nb+b)\Lg^3)=O(n\Lg^3)$, because $b^2=O(n)$. Together with the capped structure this is $O(n\Lg^5+s\,n\Lg^3)=O(n^{2-a}\Lg^5\Lambda)$.
\end{itemize}

It remains to bound the probability of an error and the expected cost of the renewals.

\subsection{The adversary}\label{pivots:sec-adversary}

\begin{proof}[Proof of \cref{thm:upper}]
The adversary chooses each operation from the answers it has seen. It does not see the sample or the running times. The latter is essential, since an assignment to a pivot takes longer than others. We may assume that the adversary is deterministic: otherwise we fix its random choices and
average over them at the end, and $m$ stands for its expectation.

Consider the \emph{ideal run}, in which every answer is exact. Its operations are determined by the adversary and the initial array, so they do not depend on $S$. For each of the first $T$ queries of the ideal run with an answer larger than $\tau$, fix one longest increasing subsequence of the queried range at that time. Its positions form a
set of at least $\tau+1$ elements that does not depend on $S$. Let $\mathcal G$ be the event that $S$ intersects all of these sets. By \cref{pivots:lem-hit} and the union bound,
\[ \Pr[\overline{\mathcal G}]\le T\cdot\frac\delta{nT}=\frac\delta n. \]
If $\mathcal G$ occurs, the actual run coincides with the ideal run up to the $T$-th answer. This follows by induction: as long as all answers were exact, the adversary has asked the same operations, and the next answer is exact by \cref{pivots:lem-reduction}. So with probability at least $1-\delta/n\ge1-\delta$ the first $T$ answers are exact. In particular, all answers among the first $T$ operations are.

\emph{Expected time.} Let $m$ of the first $t\le T$ operations of the ideal run be assignments. First we count the time on $\mathcal G$. There the assignments are those of the ideal run. Apart from renewals they take $O(m\,n^a\Lg^5\Lambda)$ time, for every sample. Consider the $i$-th assignment of the ideal run, at position $x$. The positions $z$ with $z=x$ or $z\equiv i\pmod b$ are at most $\frac nb+2$ positions that do not depend on $S$. Each of them is a pivot with probability $s/n$. So the
expected time for renewals in this assignment is
\[ \Bigl(\frac nb+2\Bigr)\frac sn\cdot O(n\Lg^2)=O(n^{2a-1}\cdot n^{1-a}\Lambda\Lg^2)=O(n^a\Lg^2\Lambda). \]
Now we count the time outside $\mathcal G$. There the adversary may have learned something about the pivots and may hit them on purpose, and all $t$ operations may be assignments. By the bounds above, even if every pivot is renewed every time, they take $O(t\,n^{2-a}\Lg^5\Lambda)$ time.
The contribution to the expectation is at most
\[ \frac\delta n\cdot O(t\,n^{2-a}\Lg^5\Lambda)=O(t\,\delta\,n^{1-a}\Lg^5\Lambda)=O(t\,\delta\,n^{3-3a}\Lg^5\Lambda). \]
The sum of the two parts is the bound of the theorem. The other bounds were shown in \cref{pivots:sec-structure}. Drawing the sample takes $O(n)$ time, by a partial Fisher--Yates shuffle.
\end{proof}

As $3-3a\le a$ and $\delta\le1$, the theorem implies, for a sequence of operations fixed in advance, that $m$ assignments and $q$ queries take $O((m\,n^a+q\,n^{3-3a})\Lg^5\Lambda)$ expected time together. \Cref{thm:upper} itself is formalised (see \cref{sec:formal}), including randomised adversaries, the drawing of the sample and the computation of the parameters.

\subsection{Insertions and deletions}\label{pivots:sec-indel}

Now let the input be a list of integers. An operation inserts an element at an arbitrary place or deletes an arbitrary element, and later elements change their positions. The maximum length $n$ of the list is fixed in advance, and nothing is inserted into a list with $n$ elements. Queries refer to the current numbering.

\begin{theorem}\label{pivots:thm-indel}
Under insertions and deletions at arbitrary places in a list of at most $n\ge1$ integers:
\begin{enumerate}[label=(\alph*),nosep]
\item For every cap $\tau\ge0$ there is a deterministic structure that answers $\min(\tau,\LIS)$ of a range in $O(\Lg^2)$ worst-case time and takes $O((\tau+1)\Lg^7)$ amortised time per insertion or deletion, with $O(n\Lg^4)$ preprocessing time and $O(n\Lg^5)$ space.
\item For $3/4\le a\le1$, $T\ge1$ and $0<\delta\le1$ there is a randomised structure for exact range-LIS with the guarantees of \cref{thm:upper} on correctness, query time, preprocessing time and space. For $t\le T$ let $m$ be the expected number of insertions and deletions among the first $t$ operations if every query is answered exactly. The insertions and deletions among the first $t$ operations take
$O\bigl((m\,n^{a}+t\,\delta\,n^{3-3a})\Lg^7\Lambda\bigr)$ time in total, in expectation.
\end{enumerate}
\end{theorem}

\begin{proof}
We keep the list, in order, in an array with gaps, a well-known technique~\cite{IKR81,BH06}, and use the structures for assignments on this array without any change. The empty positions do not matter for the LIS.

\emph{The array.} Let $h=\lfloor\log_2\lfloor n/\Lg\rfloor\rfloor+1$ if $n\ge\Lg$, and $h=1$ otherwise; so $h\le\Lg$. The array has $2^h$ \emph{segments} of $g=2\Lg$ positions, hence $N=2^hg=O(n)$ positions. The elements of a segment are always at its left end. The segments are the leaves of a complete binary tree, and every node stores the number of
elements below it. A node of height $j$ may have at most $2^j(g-j)$ elements. So a segment can be full, and larger parts of the array must have a little more room. The root may have $2^h(g-h)\ge2^h\Lg\ge n$ elements.

\emph{Updates.} For a deletion we write one segment again. For an insertion we go down from the root towards the place of the new element as long as the next child is not full, that is, has fewer elements than it may have. If we reach a segment, we write it again. Otherwise we stop at a node $\nu$ of height $j$ whose next child is full. Then we distribute the elements below $\nu$ and the new one evenly (the numbers differ by at most one) over all segments
below $\nu$. This writes $2^jg$ positions. Every node of height $i<j$ below $\nu$ then has at most $2^i(g-j)$ elements, since $\nu$ has at most $2^j(g-j)$.

\emph{Amortisation.} For a node of height $i<h$ with $e$ elements let its excess be $\max(0,\,e-2^i(g-i-1))$. The potential is the sum of all excesses. It is $0$ after preprocessing, which distributes the elements evenly. The new element increases the excess of each node on its path by at most $1$, and a deletion increases none. So an operation without redistribution writes $g$ positions and increases the potential by at most $h$. A redistribution below $\nu$ reduces all excesses below $\nu$ to $0$, and only the $h-j$ nodes of height
$j,\dots,h-1$ on the path can gain. The full child had $2^{j-1}(g-j+1)$ elements, so
its excess was $2^{j-1}$. Hence the $2^jg$ positions are paid for if every unit of potential pays for $2g$ positions. The amortised number of written positions is at most $g+2gh$ in the first case and $2^jg+2g(h-j-2^{j-1})=2g(h-j)$ in the second, so always at most $(2h+1)g\le5\Lg^2$. The work in the binary tree is $O(1)$ for every written position.

\emph{Queries.} The tree gives the positions of the first and the last element of the query in $O(\Lg)$ time.

\emph{(a)} This follows from \cref{thm:capped} for $N=O(n)$ positions, with $O(\Lg^2)$ assignments for each insertion or deletion.

\emph{(b)} We use \cref{thm:upper} for $N$ positions, with $(5\Lg^2+1)T$ operations and error probability $\delta/N$. This changes the factor $\Lambda$ only by a constant. The array and its changes depend only on the operations on the list, and not on the sample. So the sequence of assignments and queries on the array is fixed in the ideal run, and the argument of \cref{pivots:sec-adversary} applies. The $m$ insertions and deletions become at most $5\Lg^2m$ assignments. Outside the event
that all answers are exact, $t$ operations become at most $5\Lg^2t$ assignments. This gives the additional factor $\Lg^2$.
\end{proof}

In contrast to \cref{thm:upper}, a single insertion can be as expensive as moving all elements, and we state no useful worst-case bound for it. \Cref{pivots:thm-indel} is also formalised, part (b) only for deterministic adversaries, a given sample and given parameters (\cref{sec:formal}).

\section{Conditional lower bounds}\label{sec:lower}

This section proves \cref{thm:lower,thm:lower-rand}. Both follow from one family of arrays, in which a range-LIS query
evaluates $\max_i(M_{j,i}+v_i)$ for a fixed Boolean matrix $M$ and a vector $v$ that can be changed by point assignments.
The use of such arrays for dynamic LIS is due to Gawrychowski and Janczewski~\cite{GJ21lower}, who showed under the OMv conjecture
that insertions, deletions and range queries cannot all take $O(n^{1/3-\eps})$ amortised time. Our arrays have different weights, which make them short enough to give
both inequalities of \cref{thm:lower}; the two lines meet at $a=b=1/3$. We write $[k]=\{1,\dots,k\}$.

\subsection{Online matrix-vector problems}\label{lower:omv}

\begin{definition}[OMv]\label{lower:def-omv}
The input is a Boolean $n\times n$ matrix $M$, followed by $n$ Boolean vectors $v^1,\dots,v^n$ given one at a time.
The Boolean product $Mv^t$ must be output before $v^{t+1}$ is given.
\end{definition}

\begin{conjecture}[OMv conjecture {\cite{HKNS15}}]\label{lower:conj}
For no constant $\eps>0$ is there an algorithm that solves OMv in total time $O(n^{3-\eps})$ with error probability at most $1/3$.
\end{conjecture}

\begin{definition}[$\gamma$-OuMv {\cite{HKNS15}}]\label{lower:def-oumv}
Let $\gamma>0$ be a constant. The input consists of $n_1,n_2,n_3\ge1$ with $n_1=\lfloor n_2^\gamma\rfloor$ and a Boolean $n_1\times n_2$
matrix $M$, which may be preprocessed, followed by $n_3$ pairs $(u^t,v^t)$ of Boolean vectors given one at a time. The bit
$(u^t)^{\top}Mv^t=\bigvee_{j,i}(u^t_j\wedge M_{j,i}\wedge v^t_i)$ must be output before the next pair is given.
\end{definition}

\subsection{The gadget}\label{lower:gadget}

Let $M$ be a Boolean $C\times R$ matrix with $C,R\ge1$, and let $v\in\{0,1\}^R$. We define an array $A_{M,v}$ and, for every row $j\in[C]$
of $M$, a query range.

\paragraph{Weighted points.}
Put $Y=3C+1$ and $S=3\min(C,R)+1$. A \emph{point} with base $x\ge0$ and weight $w\le S$ stands for the $w$ consecutive cells
$xS,\,xS+1,\,\dots,\,xS+w-1$. The points used are listed below, for $p\in[C]$ and $i\in[R]$.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
point & base & weight & role\\
\midrule
$s_p$ & $p$ & $1$ & start of query $p$\\
$t_{p,i}$ & $(i-1)Y+C+p$ & $3\min(p,i)+M_{p,i}$ & turn, carries $M_{p,i}$\\
$\ell_{p,i}$ & $(i-1)Y+3C+1-p$ & $3\min(p,i)$ & left grid\\
$b_i$ & $iY$ & $1$ & toggle, carries $v_i$\\
$r_{i,p}$ & $iY+p$ & $3\min(p,R+1-i)$ & right grid\\
$e_p$ & $RY+2C+1-p$ & $1$ & end of query $p$\\
\bottomrule
\end{tabular}
\end{center}
The toggle $b_i$ is one cell. It holds $iYS$ if $v_i=1$ (\emph{active}) and $-1$ if $v_i=0$ (\emph{inactive}).

\paragraph{Order of positions.}
The array consists of the left columns $C,C-1,\dots,1$, then the toggles $b_R,b_{R-1},\dots,b_1$, then the right columns $1,2,\dots,C$, where
\begin{align*}
\text{left column }p:&\quad s_p,\ \ell_{p,1},\ell_{p,2},\dots,\ell_{p,R},\ t_{p,R},t_{p,R-1},\dots,t_{p,1};\\
\text{right column }p:&\quad r_{1,p},r_{2,p},\dots,r_{R,p},\ e_p .
\end{align*}
The idea is that a heavy chain for query $j$ starts in the left column $j$, climbs there to some row $i$, takes the turn $t_{j,i}$, moves through row $i$ over the columns $j-1,\dots,1$, passes the toggle $b_i$, then moves right through row $i$ to the right column $j$, and climbs there.
The weights $3\min(\cdot,\cdot)$ make all these chains equally heavy, up to the bits $M_{j,i}$ and $v_i$. A chain that takes a further turn, to collect another bit of $M$, loses at least $3$ and gains at most $1$.

Query $j$ asks for the range from the cell $s_j$ to the cell $e_j$. This range contains exactly the left columns $j,\dots,1$, all toggles, and
the right columns $1,\dots,j$.

\paragraph{Order of values.}
The bases of all points are distinct. In increasing order they are: first $s_1,\dots,s_C$; then, for $i=1,\dots,R$ in turn, the points of \emph{row} $i$,
\begin{equation}\label{lower:values}
t_{1,i}<t_{2,i}<\dots<t_{C,i}\;<\;\ell_{C,i}<\ell_{C-1,i}<\dots<\ell_{1,i}\;<\;b_i\;<\;r_{i,1}<r_{i,2}<\dots<r_{i,C};
\end{equation}
and finally $e_C<e_{C-1}<\dots<e_1$. Since weights are at most $S$, all cells of a point with smaller base are smaller than all cells of a point with larger base.
The value $-1$ is smaller than every other value.

\begin{lemma}[Size and toggles]\label{lower:size}
The length of $A_{M,v}$ does not depend on $v$ and is at most $13\,CR\min(C,R)$. Changing one bit $v_i$ changes one cell, whose position does not
depend on $v$. All values are integers of absolute value polynomial in $CR$, and the array, the query ends and the toggle positions can be computed from
$M$ and $v$ in time linear in the length.
\end{lemma}
\begin{proof}
The points $\ell_{p,i}$, $t_{p,i}$ and $r_{i,p}$ have weights at most $3\min(C,R)$, $3\min(C,R)+1$ and $3\min(C,R)$. So the length is at most
$9CR\min(C,R)+CR+2C+R\le13\,CR\min(C,R)$. The other claims are immediate from the definition.
\end{proof}

\begin{theorem}[Gadget formula]\label{lower:formula}
For all $C,R\ge1$, $M\in\{0,1\}^{C\times R}$, $v\in\{0,1\}^R$ and $j\in[C]$, the answer to query $j$ on $A_{M,v}$ is
\[
K_j+\max_{i\in[R]}\,(M_{j,i}+v_i),\qquad\text{where } K_j=3j(R+1)+2 .
\]
\end{theorem}

\paragraph{Example.}
Let $C=R=2$, $M_{1,\cdot}=(0,1)$, $M_{2,\cdot}=(1,0)$ and $v=(1,0)$. Then $Y=S=7$, and the points in order of position are as follows.
\begin{center}
\small\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}l|cccccccccc|cc|cccccc@{}}
\toprule
point & $s_2$ & $\ell_{2,1}$ & $\ell_{2,2}$ & $t_{2,2}$ & $t_{2,1}$ & $s_1$ & $\ell_{1,1}$ & $\ell_{1,2}$ & $t_{1,2}$ & $t_{1,1}$
 & $b_2$ & $b_1$ & $r_{1,1}$ & $r_{2,1}$ & $e_1$ & $r_{1,2}$ & $r_{2,2}$ & $e_2$\\
base & 2 & 5 & 12 & 11 & 4 & 1 & 6 & 13 & 10 & 3 & -- & 7 & 8 & 15 & 18 & 9 & 16 & 17\\
weight & 1 & 3 & 6 & 6 & 4 & 1 & 3 & 3 & 4 & 3 & 1 & 1 & 3 & 3 & 1 & 6 & 3 & 1\\
\bottomrule
\end{tabular}
\end{center}
The inactive toggle $b_2$ is the cell $-1$, and the array has $53$ cells. Query $2$ covers everything. Its answer is $K_2+M_{2,1}+v_1=20+2=22$, attained by
$s_2,t_{2,1},\ell_{1,1},b_1,r_{1,1},r_{1,2},r_{2,2},e_2$ with weights $1+4+3+1+3+6+3+1$. Query $1$ covers the points from $s_1$ to $e_1$. Its answer is
$K_1+1=12$, because row $1$ of $M$ and $v$ have no common $1$. \Cref{fig:gadget} shows the array.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,line width=0.4pt,
  dot/.style={circle,fill=black,inner sep=0pt,minimum size=3.4pt},
  off/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=3.4pt},
  lab/.style={inner sep=1.6pt},
  heavy/.style={blue!65!black,line width=1.3pt},
  worse/.style={black,line width=0.7pt,dash pattern=on 2.4pt off 1.6pt}]
\fill[black!7] (0.37,0.580) rectangle (13.69,2.204);
\node[left] at (0.37,1.392) {row $1$};
\fill[black!7] (0.37,2.204) rectangle (13.69,3.828);
\node[left] at (0.37,3.016) {row $2$};
\draw[white,line width=1.5pt] (0.37,2.204) -- (13.69,2.204);
\node[anchor=base] at (2.22,4.678) {left column $2$};
\draw[black!55,densely dotted] (4.07,-0.228) -- (4.07,4.908);
\node[anchor=base] at (5.92,4.678) {left column $1$};
\draw[black!55,densely dotted] (7.77,-0.228) -- (7.77,4.908);
\node[anchor=base] at (8.51,4.678) {toggles};
\draw[black!55,densely dotted] (9.25,-0.228) -- (9.25,4.908);
\node[anchor=base] at (10.36,4.678) {right column $1$};
\draw[black!55,densely dotted] (11.47,-0.228) -- (11.47,4.908);
\node[anchor=base] at (12.58,4.678) {right column $2$};
\draw[worse] (5.18,1.392) -- (6.66,2.320) -- (10.36,3.480) -- (12.58,3.712);
\draw[heavy] (0.74,0.464) -- (3.70,0.928) -- (5.18,1.392) -- (8.88,1.624) -- (9.62,1.856) -- (11.84,2.088) -- (12.58,3.712) -- (13.32,3.944);
\node[dot] at (0.74,0.464) {}; \node[lab,below right] at (0.74,0.464) {$s_2$};
\node[dot] at (1.48,1.160) {}; \node[lab,above] at (1.48,1.160) {$\ell_{2,1}$};
\node[dot] at (2.22,2.784) {}; \node[lab,above] at (2.22,2.784) {$\ell_{2,2}$};
\node[dot] at (2.96,2.552) {}; \node[lab,above] at (2.96,2.552) {$t_{2,2}$};
\node[dot] at (3.70,0.928) {}; \node[lab,below] at (3.70,0.928) {$t_{2,1}$};
\node[dot] at (4.44,0.232) {}; \node[lab,above] at (4.44,0.232) {$s_1$};
\node[dot] at (5.18,1.392) {}; \node[lab,below right] at (5.18,1.392) {$\ell_{1,1}$};
\node[dot] at (5.92,3.016) {}; \node[lab,above] at (5.92,3.016) {$\ell_{1,2}$};
\node[dot] at (6.66,2.320) {}; \node[lab,above] at (6.66,2.320) {$t_{1,2}$};
\node[dot] at (7.40,0.696) {}; \node[lab,above] at (7.40,0.696) {$t_{1,1}$};
\node[off] at (8.14,0.000) {}; \node[lab,right] at (8.14,0.000) {$b_2$};
\node[dot] at (8.88,1.624) {}; \node[lab,above left] at (8.88,1.624) {$b_1$};
\node[dot] at (9.62,1.856) {}; \node[lab,below right] at (9.62,1.856) {$r_{1,1}$};
\node[dot] at (10.36,3.480) {}; \node[lab,above] at (10.36,3.480) {$r_{2,1}$};
\node[dot] at (11.10,4.176) {}; \node[lab,above] at (11.10,4.176) {$e_1$};
\node[dot] at (11.84,2.088) {}; \node[lab,below right] at (11.84,2.088) {$r_{1,2}$};
\node[dot] at (12.58,3.712) {}; \node[lab,below right] at (12.58,3.712) {$r_{2,2}$};
\node[dot] at (13.32,3.944) {}; \node[lab,right] at (13.32,3.944) {$e_2$};
\node[left] at (0.37,-0.42) {weight};
\node at (0.74,-0.42) {$1$};
\node at (1.48,-0.42) {$3$};
\node at (2.22,-0.42) {$6$};
\node at (2.96,-0.42) {$6$};
\node at (3.70,-0.42) {$4$};
\node at (4.44,-0.42) {$1$};
\node at (5.18,-0.42) {$3$};
\node at (5.92,-0.42) {$3$};
\node at (6.66,-0.42) {$4$};
\node at (7.40,-0.42) {$3$};
\node at (8.14,-0.42) {$1$};
\node at (8.88,-0.42) {$1$};
\node at (9.62,-0.42) {$3$};
\node at (10.36,-0.42) {$3$};
\node at (11.10,-0.42) {$1$};
\node at (11.84,-0.42) {$6$};
\node at (12.58,-0.42) {$3$};
\node at (13.32,-0.42) {$1$};
\draw (4.32,-0.72) -- (4.32,-0.88) (4.32,-0.8) -- (11.22,-0.8) (11.22,-0.72) -- (11.22,-0.88);
\node[fill=white,inner sep=2pt] at (7.77,-0.8) {query $1$};
\draw (0.62,-1.04) -- (0.62,-1.20) (0.62,-1.12) -- (13.44,-1.12) (13.44,-1.04) -- (13.44,-1.20);
\node[fill=white,inner sep=2pt] at (7.03,-1.12) {query $2$};
\end{tikzpicture}
\caption{The array of the example ($C=R=2$, $M_{2,1}=M_{1,2}=1$, $v=(1,0)$), with one dot for each weighted point, ordered by position from left to right and by base from bottom to top; the inactive toggle $b_2$ (white) has the value $-1$.
The solid path is optimal for query $2$: it takes the turn $t_{2,1}$, passes the active toggle $b_1$ and has weight $1+4+3+1+3+6+3+1=22$.
The dashed path leaves it at $\ell_{1,1}$ for a second turn $t_{1,2}$ and joins it again at $r_{2,2}$, with total weight only $1+4+3+4+3+3+1=19$.}
\label{fig:gadget}
\end{figure}

\subsection{Proof of the gadget formula}\label{lower:proof}

Fix a query $j$. A \emph{chain} is a sequence of points in its range, increasing in position, in which every point
precedes the next also in value. Its weight is the sum of the weights of its points. The cells of a point are contiguous and increasing. An inactive toggle has the value $-1$, which is less than every other value, and the values of all other
different points compare as their bases do. So a strictly increasing subsequence visits points that form a chain. In the other direction, all cells of the points of a chain form a strictly increasing subsequence. Two inactive toggles are equal and never lie on a common chain. Hence the answer to query $j$ is the largest weight of a chain.

\paragraph{Grid weights.}
For $p\in[j]$ and $i\in[R]$ put
\[
g(p,i)=ji-\sum_{k=1}^{p-1}\min(k,i).
\]
It will turn out that $1+3g(p,i)$ is, up to the contributions of $M$, the largest weight that a chain in the left columns can collect up to $\ell_{p,i}$.

\begin{lemma}\label{lower:g}
Let $1\le p'\le p\le j$ and $1\le i\le i'\le R$. Then:
\begin{enumerate}[label=(\alph*),nosep]
\item $g(p,i)\le g(1,i)=ji$, and $g(j,i)=\sum_{k=1}^{i}\min(j,k)\ge1$;
\item if $p'<p$, then $g(p',i)\ge g(p,i)+\min(p',i)$;
\item if $i<i'$, then $g(p',i')\ge g(p,i)+\min(p',i')+(j-p')$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $1\le q\le j$ and $m\ge1$, with $g(q,0)=0$,
\begin{equation}\label{lower:step}
g(q,m)-g(q,m-1)=j-|\{k<q:k\ge m\}|=j-\max(0,q-m)=(j-q)+\min(q,m)\ge1 .
\end{equation}
(a) The first claim is clear from the definition. The second follows by summing~\eqref{lower:step} for $q=j$.
(b) The difference is $\sum_{k=p'}^{p-1}\min(k,i)$, whose first term is $\min(p',i)$.
(c) By (b), $g(p,i)\le g(p',i)$. Sum~\eqref{lower:step} for $q=p'$ over $m=i+1,\dots,i'$. All terms are positive and the last one is $(j-p')+\min(p',i')$.
\end{proof}

\paragraph{Lower bound.}
Let $i\in[R]$. Consider the chain
\[
s_j,\ \ell_{j,1},\dots,\ell_{j,i-1},\ t_{j,i},\ \ell_{j-1,i},\dots,\ell_{1,i},\ [\,b_i\,],\ r_{i,1},\dots,r_{i,j},\ r_{i+1,j},\dots,r_{R,j},\ e_j,
\]
where $b_i$ is included only if $v_i=1$. Positions increase by construction, and values increase by~\eqref{lower:values}. By \cref{lower:g}(a) the
weight of the part before $b_i$ is
\[
1+3\sum_{k=1}^{i}\min(j,k)+M_{j,i}+3\sum_{p=1}^{j-1}\min(p,i)=1+3g(j,i)+3\bigl(ji-g(j,i)\bigr)+M_{j,i}=1+3ji+M_{j,i}.
\]
With $i^*=R+1-i$, the right grid points contribute
$3\sum_{p=1}^{j}\min(p,i^*)+3\sum_{k=1}^{i^*-1}\min(j,k)=3ji^*$, by the same identity with $i^*$ in place of $i$. Together with $v_i$ for the toggle and $1$ for $e_j$,
the total is $2+3j(R+1)+M_{j,i}+v_i$. Choosing the best $i$ shows that the answer is at least $K_j+\max_i(M_{j,i}+v_i)$.

\paragraph{Upper bound, left part.}
Call the points $\ell_{p,i}$ and $t_{p,i}$ with $p\le j$ the \emph{left points}, and define
\begin{align*}
\Phi(\ell_{j,i})&=1+3g(j,i), & \Phi(\ell_{p,i})&=1+3g(p,i)+M_{j,i}\quad(p<j),\\
\Phi(t_{j,i})&=1+3g(j,i)+M_{j,i}, & \Phi(t_{p,i})&=3g(p,i)\quad(p<j).
\end{align*}
So a chain can collect the bonus $M_{p,i}$ at full value only in its first column $p=j$. In every other column a turn costs more than its bonus brings.

\begin{lemma}\label{lower:left}
Every chain that ends in a left point $x$ has weight at most $\Phi(x)$. In particular, if $x$ is in row $i$, the weight is at most $1+3ji+M_{j,i}$.
\end{lemma}
\begin{proof}
The second claim follows from the first by \cref{lower:g}(a). We prove the first by induction on the number of left points in the chain. Before its left points the chain contains at most
one point, of the form $s_p$, since $s_j,\dots,s_1$ appear in decreasing order of value and no left point is smaller than an $s_p$.

\emph{No left point before $x$.} The weight is at most $1$ plus the weight of $x$. For $x=\ell_{j,i}$ and $x=t_{j,i}$ this is at most $\Phi(x)$,
because $g(j,i)\ge\min(j,i)$ by \cref{lower:g}(a). For $p<j$, parts (a) and (b) give $g(p,i)\ge g(j,i)+\min(p,i)\ge1+\min(p,i)$. Hence
$1+3\min(p,i)\le\Phi(\ell_{p,i})$ and $1+3\min(p,i)+M_{p,i}\le 3g(p,i)=\Phi(t_{p,i})$.

\emph{The previous left point is $y$,} in column $q$ and row $i'$. Then $q\ge p$ by the order of positions and $i'\le i$ by the order of values, where $p$ and $i$ are the column and row of $x$.
By induction the chain up to $y$ has weight at most $\Phi(y)\le1+3g(q,i')+M_{j,i'}$.
\begin{itemize}[nosep]
\item $x=\ell_{j,i}$. Then $q=j$. In a column all points $\ell$ precede all points $t$ in position, so $y=\ell_{j,i'}$ with $i'<i$. By \cref{lower:g}(c),
$\Phi(y)+3\min(j,i)=1+3g(j,i')+3\min(j,i)\le\Phi(x)$.
\item $x=t_{j,i}$. Again $q=j$. The points $t_{j,R},\dots,t_{j,1}$ appear in decreasing order of value, so $y=\ell_{j,i'}$. As $t_{j,i}<\ell_{j,i}$ in value, $i'<i$.
By (c), $\Phi(y)+3\min(j,i)+M_{j,i}\le\Phi(x)$.
\item $x=\ell_{p,i}$ with $p<j$ and $i'=i$. If $q=p$, then $y$ would be $t_{p,i}$, which comes after $x$ in position. So $q>p$, and
$\Phi(y)+3\min(p,i)\le1+3g(p,i)+M_{j,i}=\Phi(x)$ by (b).
\item $x=\ell_{p,i}$ with $p<j$ and $i'<i$. By (c), $\Phi(y)+3\min(p,i)\le1+3g(p,i)-3(j-p)+M_{j,i'}\le 3g(p,i)-1<\Phi(x)$.
\item $x=t_{p,i}$ with $p<j$. Row $i$ has no left point that is smaller than $t_{p,i}$ and precedes it in position:
the smaller ones are $t_{p'',i}$ with $p''<p$, which come later. So $i'<i$, and by (c)
\[
\Phi(y)+3\min(p,i)+M_{p,i}\le 1+3g(p,i)-3(j-p)+M_{j,i'}+M_{p,i}\le 3g(p,i)=\Phi(x).\qedhere
\]
\end{itemize}
\end{proof}

\paragraph{Upper bound, right part.} The right grid is handled by a similar argument, with the chain read backwards.
\begin{lemma}\label{lower:right}
A chain of points $r_{i',p}$ with $p\le j$ and all $i'\ge i$ has weight at most $3j(R+1-i)$.
\end{lemma}
\begin{proof}
If $r_{i',p}$ precedes $r_{i'',p'}$ in a chain, then $p\le p'$ and $i'\le i''$, and the two points differ. Read the chain backwards and write a point $r_{i',p}$ as the pair
$(p,m)$ with $m=R+1-i'$. Along the reversed chain $p$ does not increase, $m$ does not decrease, and consecutive pairs differ. The weight of a pair is $3\min(p,m)$.
By \cref{lower:g}, the reversed chain has weight at most $3g(p,m)$ if it ends in $(p,m)$: for its first pair, $g(p,m)\ge\min(p,m)$ by (a) and (b),
and each further pair is covered by (b) or (c). Finally $g(p,m)\le jm\le j(R+1-i)$.
\end{proof}

\paragraph{Upper bound, conclusion.}
Take any chain in the range of query $j$. The points $e_1,\dots,e_j$ are larger than all other points and appear in decreasing order of value, so
the chain contains at most one of them, as its last point. The active toggles also appear in decreasing order of value, so the chain contains at
most one active toggle. It contains at most one inactive toggle, and only as its first point. We distinguish three cases.
\begin{enumerate}[nosep]
\item \emph{The chain contains an active toggle $b_i$.} The points before $b_i$ either consist of at most one inactive toggle, or of at most one $s_p$ followed by left points in
rows $i'\le i$. By \cref{lower:left} their weight is at most $1+3ji+M_{j,i}$: this is clear if there is no left point or if the last one is in row $i$, and otherwise the weight is at most $1+3j(i-1)+1\le 1+3ji$.
After $b_i$ come right grid points in rows at least $i$, of weight at most $3j(R+1-i)$ by \cref{lower:right}, and at most one $e_p$. As $v_i=1$, the total is at most
\[
(1+3ji+M_{j,i})+1+3j(R+1-i)+1=K_j+M_{j,i}+v_i .
\]
\item \emph{It contains no active toggle but some left point.} Let $i$ be the row of its last left point. By \cref{lower:left} the weight up to there is at most
$1+3ji+M_{j,i}$. All later right grid points are in rows at least $i$. The total is at most
$1+3ji+M_{j,i}+3j(R+1-i)+1=K_j+M_{j,i}$.
\item \emph{It contains neither.} Then it has at most one point that is an $s_p$ or an inactive toggle, then right grid points, then at most one $e_p$.
The total is at most $1+3jR+1<K_j$.
\end{enumerate}
In every case the weight is at most $K_j+\max_i(M_{j,i}+v_i)$. This proves \cref{lower:formula}.\qed

\subsection{From OuMv to range-LIS}\label{lower:reduction}

Let $M$ be a $C\times R$ matrix, so $n_1=C$ and $n_2=R$. In preprocessing, build $A_{M,0}$ together with the query ranges, the constants $K_j$ and the toggle positions, and give the
array to a range-LIS structure. Its length is denoted by $N$. To process a pair $(u,v)$:
\begin{enumerate}[nosep]
\item for each $i$ where $v_i$ differs from the previous vector, assign the cell $b_i$ its new value, so that the array becomes $A_{M,v}$;
\item for each $j$ with $u_j=1$, ask query $j$;
\item output $1$ if some answer equals $K_j+2$, and $0$ otherwise.
\end{enumerate}
This is at most $R$ assignments and $C$ queries. By \cref{lower:formula}, query $j$ returns $K_j+2$ exactly if $M_{j,i}=v_i=1$ for some $i$, so the output is $u^{\top}Mv$.
The operations are determined by $M$ and the pairs. They do not depend on the answers of the structure.

\paragraph{Small values.}
All values that can ever occur are known in preprocessing: those of $A_{M,0}$ and the $R$ active toggle values. These are at most $N+R\le2N$ distinct integers, since every toggle is a cell of the array.
We replace each by its rank among them, which changes no answer. So the structure only has to handle values in $\{1,\dots,2N\}$.

\paragraph{Amortised bounds.}
By the definition of amortised time before \cref{thm:lower}, there is a constant $\kappa$ such that, after preprocessing an arbitrary array
of length $N$, every sequence of $t_u$ assignments and $t_q$ queries takes total time at most
\begin{equation}\label{lower:amort}
\kappa\bigl((N+t_u)N^a+(N+t_q)N^b\bigr).
\end{equation}
The terms $N$ allow the structure to charge for the elements of the initial array.

\paragraph{Choice of parameters.}
Suppose $a,b\ge0$ and $2a+b<1$ or $a+2b<1$. Then $a,b<1$. These conditions are strict, and~\eqref{lower:amort} only grows with $a$ and $b$, so we may increase $a$ and $b$ slightly and
assume that they are rational. We also take $\kappa$ and the exponent of the preprocessing time to be integers. Then all block sizes and time budgets below can be computed.
Define rational numbers $\delta,\alpha,\beta>0$ by
\begin{equation}\label{lower:params}
\begin{array}{llll}
\text{if }2a+b<1: & \delta=\tfrac14(1-2a-b), & \alpha=a+\delta, & \beta=b+2\delta;\\[2pt]
\text{otherwise:} & \delta=\tfrac14(1-a-2b), & \alpha=a+2\delta, & \beta=b+\delta.
\end{array}
\end{equation}
In the first case $2\alpha+\beta=1$ and in the second $\alpha+2\beta=1$. In both, $\alpha\ge a+\delta$ and $\beta\ge b+\delta$.

\begin{lemma}\label{lower:arith}
Let $\gamma=\alpha/\beta$, $R\ge1$ and $C=\lfloor R^\gamma\rfloor$, and let $N$ be the length of $A_{M,v}$. Then
\[
R\,N^a+C\,N^b+R+C\;\le\;42\,C^{1-\delta/\alpha}R .
\]
\end{lemma}
\begin{proof}
Put $m=R^{1/\beta}\ge1$. Then $R=m^\beta$ and $\frac12m^\alpha\le C\le m^\alpha$. By \cref{lower:size}, $N$ is at most $13C^2R\le13m^{2\alpha+\beta}$ and at most
$13CR^2\le13m^{\alpha+2\beta}$, so $N\le13m$ in both cases. Since $a,b\le1$,
\begin{align*}
R\,N^a&\le13R\,m^{\alpha-\delta}\le26\,CR\,m^{-\delta}, & R&\le R\,m^{\alpha-\delta}\le2\,CR\,m^{-\delta},\\
C\,N^b&\le13C\,m^{\beta-\delta}=13\,CR\,m^{-\delta}, & C&=CR\,m^{-\beta}\le CR\,m^{-\delta}.
\end{align*}
The sum is at most $42\,CR\,m^{-\delta}$, and $m^{-\delta}\le C^{-\delta/\alpha}$.
\end{proof}

So for each pair the reduction beats the trivial bound $CR=n_1n_2$ by a polynomial factor, provided that the terms $N\cdot N^a$ and $N\cdot N^b$
in~\eqref{lower:amort} are paid for.

\begin{lemma}\label{lower:alg}
Suppose a structure as in \cref{thm:lower} exists with $2a+b<1$ or $a+2b<1$. Then there are constants $\gamma,\eps,c>0$, with $\gamma$ rational, and a deterministic algorithm for
$\gamma$-OuMv that, on all instances with $n_3\ge(n_1n_2)^2$, takes $O((n_1n_2)^c)$ time for preprocessing and $O(n_1^{1-\eps}n_2n_3)$ time for all pairs together.
\end{lemma}
\begin{proof}
Use the reduction with $\gamma=\alpha/\beta$ and put $\eps=\delta/\alpha$. By \cref{lower:size}, $N\le13(CR)^2$, so preprocessing takes time polynomial in $CR$. For the pairs, $t_u\le n_3R$ and $t_q\le n_3C$. If
$n_3\ge(CR)^2$, then $N\le13n_3$. Hence~\eqref{lower:amort} is at most $14\kappa n_3(R\,N^a+C\,N^b)$. The remaining work is $O(R+C)$ per pair. Apply \cref{lower:arith}.
\end{proof}

\subsection{Many pairs, and the proof of \texorpdfstring{\cref{thm:lower}}{the deterministic lower bound}}\label{lower:many}

The condition $n_3\ge(n_1n_2)^2$ in \cref{lower:alg} comes from amortisation. A structure may spend $N^{1+a}$ time on its first assignment. With few pairs this cost is not
covered by the number of operations, and the reduction gives nothing. For worst-case bounds no such condition is needed.

Henzinger et al.~\cite[Theorem~2.7]{HKNS15} show that, under the OMv conjecture, no $\gamma$-OuMv algorithm with polynomial preprocessing time takes
$O(n_1^{1-\eps}n_2n_3)$ time for the pairs. We cannot use this statement as a black box: it concerns algorithms that are fast for all $n_1,n_2,n_3$, whereas ours is
fast only if $n_3$ is large. We use its proof instead. That proof cuts the $n\times n$ matrix of the OMv problem into blocks in several stages, and calls the OuMv algorithm
only on the final blocks, in order to list the indices $k$ with $u_k=(Mv)_k=1$ by binary search~\cite[Lemmas~2.3, 2.5, 2.10 and~2.11]{HKNS15}. In every call $n_3=n$, and the block size $n_1n_2$ is at most
$n^{\zeta}$, where the constant $\zeta>0$ may be chosen arbitrarily small after the OuMv algorithm is fixed (in the proof of their Theorem~2.2). With $\zeta\le1/2$ every call satisfies $n_3\ge(n_1n_2)^2$. We give the argument in full, with a single stage of blocks.

\begin{lemma}[after {\cite{HKNS15}}]\label{lower:chain}
Let $\gamma,\eps,c,\lambda>0$ be constants with $\gamma$ rational. Suppose a deterministic algorithm for $\gamma$-OuMv takes, on all instances with $n_3\ge(n_1n_2)^\lambda$, $O((n_1n_2)^c)$ time for
preprocessing and $O(n_1^{1-\eps}n_2n_3)$ time for all pairs together. Then OMv can be solved deterministically in time $O(n^{3-\eps'})$ for some constant $\eps'>0$.
\end{lemma}
\begin{proof}
We may assume that $c$ and $\lambda$ are integers. Put $\theta=1/(4(1+\gamma)\max(c,\lambda))$, $n_2=\lfloor n^\theta\rfloor$, $n_1=\lfloor n_2^\gamma\rfloor$ and $n_3=n$. Then $n_1n_2$, $(n_1n_2)^c$ and $(n_1n_2)^\lambda$ are all at
most $n^{1/4}$. In particular $n_3\ge(n_1n_2)^\lambda$. Also $n_1$ and $n_2$ are at least a constant times $n^{\theta\gamma}$ and $n^{\theta}$.

\emph{Algorithm.} Pad $M$ with zeros and cut it into $B=\lceil n/n_1\rceil\lceil n/n_2\rceil\le4n^2/(n_1n_2)$ blocks of size $n_1\times n_2$. Preprocess every block as a separate OuMv
instance. Given a vector $v$, cut it into pieces $v_y$ of length $n_2$ and treat each block row $x$ as follows. Start with $u=(1,\dots,1)\in\{0,1\}^{n_1}$. Go through the blocks
$M_{x,y}$ for $y=1,2,\dots$. While $u\ne0$ and the instance of $M_{x,y}$ answers $1$ to the pair $(u,v_y)$, find an index $k$ with $u_k=1$ and $(M_{x,y}v_y)_k=1$ by binary search:
keep a set of candidate indices, initially the support of $u$, ask the instance about one half of the set (rounded down), and keep that half if the answer is $1$ and the other half otherwise, until one index $k$ is left.
Record that $(Mv)_k=1$ within block row $x$, and set $u_k=0$. When the instance answers $0$, or $u=0$, go to the next block. In the end the recorded indices are exactly the ones of $Mv$ in this block row.

An instance accepts only $n_3=n$ pairs. After every $n$ pairs we return it to its state right after preprocessing, by undoing its memory writes from a log. This increases its time by at most a constant
factor. The pairs between two such resets form a \emph{run}. The last run of an instance may be shorter. For the analysis we pad it with zero pairs; the answers to earlier pairs do not depend on them.

\emph{Number of pairs.} Consider one vector and one block row. Every search starts from the support of $u$, so it ends with an index in this support, which is then removed from $u$.
Hence each index is recorded at most once. Recording it costs at most $1+\lceil\log_2n\rceil$ pairs, and each block receives at most one further pair,
answered by $0$. There are $n$ vectors and $\lceil n/n_1\rceil n_1\le2n$ indices, so the total number of pairs is at most
\begin{equation}\label{lower:pairs}
P=nB+2n^2(1+\lceil\log_2n\rceil).
\end{equation}
The number of runs is at most $B+P/n=2B+O(n\log n)$.

\emph{Time.} Preprocessing takes $O(n^2)+B\cdot O(n^{1/4})=O(n^{9/4})$. A run costs $O(n_1^{1-\eps}n_2n)$, also if it was padded. All runs together cost
\[
O\Bigl(\frac{n^2}{n_1n_2}+n\log n\Bigr)\cdot O(n_1^{1-\eps}n_2n)=O(n^3n_1^{-\eps}+n^{9/4}\log n).
\]
Preparing the pairs costs $O(n_1+n_2)$ each, in total $O(n^3/\min(n_1,n_2)+n^{9/4}\log n)$. As $n_1$ and $n_2$ are at least fixed positive powers of $n$ up to constants, everything is
$O(n^{3-\eps'})$ for some $\eps'>0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lower}]
If $2a+b<1$ or $a+2b<1$, then \cref{lower:alg} and \cref{lower:chain} with $\lambda=2$ give a deterministic OMv algorithm with running time $O(n^{3-\eps'})$. This
contradicts the OMv conjecture.
\end{proof}

The theorem also covers bounds of the form $N^{a+o(1)}$ and $N^{b+o(1)}$: apply it with $a+\eta$ and $b+\eta$ for every $\eta>0$.

\subsection{Randomised structures}\label{lower:rand}

We now prove \cref{thm:lower-rand}. By assumption there are constants $\kappa,c\ge1$ such that for every initial array of length $N$ and every operation sequence, both fixed in advance,
the expected preprocessing time is at most $\kappa N^{c}$, the expected total time of the operations is at most~\eqref{lower:amort}, and each query is answered correctly with probability at least $2/3$.

Three points need care. An output bit of the reduction depends on up to $C$ queries, so the error of a single query must first be made small. In the proof of
\cref{lower:chain} the pairs depend on earlier answers, whereas the structure is only guaranteed to work on sequences fixed in advance. This is a second reason why we need the proof
of \cite[Theorem~2.7]{HKNS15} and not only its statement. Finally, the number of pairs must stay bounded after a wrong answer. This is why the search in \cref{lower:chain} starts from the support of $u$. The
search in \cite[Lemma~2.10]{HKNS15} starts from all of $[n_1]$, and after a wrong answer it could find the same index again in every block.

\begin{proof}[Proof of \cref{thm:lower-rand}]
Suppose $2a+b<1$ or $a+2b<1$. As before we may assume that $a,b$ are rational and $\kappa,c$ integers. Take $\delta,\alpha,\beta$ from~\eqref{lower:params} and put $\gamma=\alpha/\beta$. Fix an OMv input of dimension $n$. We run the algorithm of
\cref{lower:chain} with $\theta=1/(8(1+\gamma)c)$ and with the following implementation of the OuMv instances. The gadget array of a block has
length $N\le13(n_1n_2)^2$, and $(n_1n_2)^{2c}\le n^{1/4}$, so $N\le13n$.

\emph{Implementation.} Let $P$ be the bound~\eqref{lower:pairs} on the number of pairs. Put $k=72\lceil\log_2(3n_1P)\rceil$, which is $O(\log n)$. For each block we keep $k$ independent copies of the structure
on the gadget array and feed all of them the operations of \cref{lower:reduction}. After a reset, a copy continues with fresh random bits. For one run let
\[
T=\kappa\bigl((N+n\,n_2)\lceil N^a\rceil+(N+n\,n_1)\lceil N^b\rceil\bigr),
\]
which bounds the expected time of a copy on any fixed run, padded to $n$ pairs as before. A copy is stopped for the rest of the run when it has used $24T$ steps in this run. It is
stopped for good if its preprocessing takes more than $24\kappa N^{c}$ steps. The answer to a range-LIS query is taken to be the value returned by more than $k/2$ of the
copies, and $0$ if there is none.

\emph{One query.} Consider a run whose pairs are fixed in advance, and one query in it. Preprocessing followed by this run is distributed as an execution of the structure on a fixed sequence. Dependence between different runs of a block does not matter below. By Markov's inequality, a given copy is stopped in preprocessing with probability at most $1/24$ and during the run with probability at most $1/24$.
So with probability at least $1-\frac13-\frac1{24}-\frac1{24}=\frac7{12}$ it returns the correct answer. The copies are independent. By Hoeffding's inequality, the probability that at least $k/2$ of them fail, and hence
the probability that the combined answer is wrong, is at most $\exp(-2k(\frac12-\frac5{12})^2)=e^{-k/72}\le1/(3n_1P)$.

\emph{Adaptivity.} Let $\mathcal I$ be the sequence of pairs, with their blocks and runs, that the algorithm of \cref{lower:chain} generates if every pair is answered correctly. It is
a function of the OMv input alone, so it is fixed in advance. Consider the \emph{ideal} execution, in which the copies are fed $\mathcal I$ whatever they answer. It contains at most $P$ pairs, hence at most $n_1P$ range-LIS queries. By the
previous paragraph and a union bound, with probability at least $2/3$ all combined answers in the ideal execution are correct. Assume this event, and compare with the \emph{real} execution, in which the pairs are computed from the
answers received, using the same random bits for the same copy in the same run. By induction the two executions agree: if they agree up to some pair, then the copies are in the same states and return the same answers, these are correct, and so the
real execution generates the next pair of $\mathcal I$. Hence the real execution outputs all products $Mv^t$ correctly with probability at least $2/3$.

\emph{Time.} The following bounds hold on every execution, also when answers are wrong. The number of pairs is at most $P$, because the count in the proof of \cref{lower:chain} did not use that answers are correct:
whatever the answers are, a search ends with an index in the support of $u$, which is then removed. The time per run is $O(kT+kn(n_1+n_2))$: counting steps, logging the memory writes and undoing them in a reset cost a constant factor on the at most $24kT$ steps of the copies, and the
second term pays for the bookkeeping and the votes. As $N\le13n$ and by \cref{lower:arith}, this is
$O(kn\,n_1^{1-\delta/\alpha}n_2)$. Preprocessing costs $O(kN^{c}+N\log N)=O(n^{1/4}\log n)$ per block. These are the costs assumed in \cref{lower:chain} with $\eps=\delta/\alpha$, up to a factor $O(\log n)$. So OMv is solved in time $O(n^{3-\eps'}\log n)$
with error probability at most $1/3$, which contradicts the OMv conjecture.
\end{proof}

\subsection{Remarks}\label{lower:remarks}

\begin{remark}[Relation to the formal proofs]\label{lower:lean}
The proof of \cref{thm:lower} is formalised with the gadget of this section, for structures that need to handle only values in $\{1,\dots,2N\}$, as \lean{lower_reduction} (from a structure to an OMv algorithm) and
\lean{lower} (its contrapositive, under the conjecture), both in \lean{RangeLIS.Lower.Final}. There the rows of $M$ are numbered in the reverse order, the end points $e_p$ have other values in the same order, and ranks are
computed in quadratic time, which is still polynomial preprocessing. Running times enter as declared costs, not through a machine model. The formalisation also contains two earlier proofs, one for each inequality, through two other gadgets
(\lean{L1_reduction} and \lean{L2_reduction} in \lean{RangeLIS.Headline}); the first is a rectangular version of the embedding of~\cite{GJ21lower}. The proof of \cref{thm:lower-rand} is formalised with the gadget of this section, for the same values (\lean{lower_rand_reduction} and \lean{lower_rand}). There the copies are independent of each other, but every copy keeps its own random bits in all runs and blocks, which is enough
because the union bound needs no independence. The number of copies, the rounding of the time budgets and the exponent $\theta$ also differ in constants. See \cref{sec:formal}.
\end{remark}

\begin{remark}[What is not covered]\label{lower:notcovered}
The bounds are for exact answers to queries on arbitrary subarrays. The hard instances have the following features, and nothing is claimed without them.
\begin{itemize}[nosep]
\item \emph{Two-sided queries.} The query ranges are nested and both ends vary. The argument says nothing about prefix queries $A[1..r]$, nor about the LIS of the whole array.
\item \emph{Large answers.} The answers are at least $K_j>3R$, which is a positive power of $N$ that depends on $a$ and $b$. Structures for small answers are not excluded, and \cref{thm:capped} is one: with a small cap $\tau$
both its update and its query time are small.
\item \emph{Large alphabets.} All cells except the inactive toggles have distinct values, so the number of distinct values is linear in $N$. Arrays over a small alphabet are not covered.
\item \emph{Permutations.} The arrays are not permutations, and a single assignment cannot turn one permutation into another. Models that keep a permutation, for instance by swaps, are not covered. Repeated values as such are not
essential: the proof uses only that inactive toggles are smaller than all other values and that no two of them increase from left to right. Giving the inactive $b_i$ the value $i-R-1$ instead of $-1$ makes all values distinct at all times.
\end{itemize}
\end{remark}

\section{What is machine-checked}\label{sec:formal}
The results are accompanied by a formalisation in Lean~4 with Mathlib.\footnote{%
\url{https://github.com/Matistjati/Exact-Range-LIS-under-Updates-Algorithms-and-Conditional-Lower-Bounds}, commit \texttt{970973b}.} It was written by the same AI system as the proofs, so its value lies in what the Lean kernel
checks, and in the statements, which a reader can inspect. \Cref{tab:lean} lists the final theorems. They depend on no axioms beyond the three standard
ones of Lean (\lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}).

\begin{table}[ht]\centering
\small\begin{tabular}{@{}lll@{}}\toprule
Result & Lean theorem & Scope\\\midrule
\Cref{thm:capped} & \lean{TT} & complete, in the step model below\\
\Cref{thm:upper} & \lean{upper_real} & complete, in the step model below\\
\Cref{pivots:thm-indel}(a) & \lean{TTi} & complete, in the step model below\\
\Cref{pivots:thm-indel}(b) & \lean{R6i} & deterministic adversary, given sample and parameters\\
\Cref{thm:lower} & \lean{lower_reduction} & declared costs, see below\\
\Cref{thm:lower-rand} & \lean{lower_rand_reduction} & declared costs, see below\\\bottomrule
\end{tabular}
\caption{The final theorems of the formalisation, in the Lean namespace \lean{RangeLIS.Headline}, except \lean{upper_real} (in \lean{RangeLIS.Sample}) and the last two (in \lean{RangeLIS.Lower.Final}).}\label{tab:lean}
\end{table}

\paragraph{Upper bounds.}
For each structure, one theorem covers correctness, running time and memory of the same definitions. Running time is counted in \emph{steps} that
the definitions return with their values. A step pays for a constant number of constant-time operations, such as arithmetic on
numbers, reading an array cell or building a list cell. The following points are outside Lean.
\begin{itemize}[nosep]
\item A step is not a machine instruction. (The formal proof of Akiba~\cite{Akiba26dynamic} for dynamic LIS is stronger in this respect: it is about a fixed program on a RAM that is defined in Lean.) That the count bounds the time on a word RAM up to a constant, when values and numbers polynomial in $nT/\delta$ fit in $O(1)$ words, is not checked by Lean; a reader has to compare the definitions with the claim. Lean does not check that a definition charges for all its work. In the first version of the theorems, the charges of some basic routines (sorting, binary search, the static range-LIS structure and the product of kernels) are written by
hand next to the code. For \lean{TT}, and for \lean{R6}, a version of \cref{thm:upper} for deterministic adversaries, a given sample and given parameters, there is a second version (\lean{TT_stepwise} and \lean{R6_stepwise} in \lean{RangeLIS.Charges}) in which every call and every list cell pays for itself; the constants are $7$ times as large.
\item The memory bound is for the memory between two operations. It counts the steps spent on what is stored since it was last rebuilt. That a step creates $O(1)$ memory cells, and that
replaced parts are freed, is not checked by Lean.
\item A uniform random number below $m\le n$ costs one step. For \cref{thm:upper}, the theorem \lean{upper_real} covers randomised adversaries, the drawing of the sample and the computation of the parameters, with $\tau$ and $b$ rounded to
powers of two. For real $a$ and $\delta$ it shows that there are fractions close enough to $a$ and $\delta$, and these are the input of the algorithm. The version for insertions and deletions, \lean{R6i}, is for deterministic adversaries, a given sample and given parameters.
\item So for \cref{thm:upper} no single theorem has everything: \lean{upper_real} uses the charges written by hand, and \lean{R6_stepwise} has the restrictions of \lean{R6}.
\end{itemize}

\paragraph{Lower bounds.}
Lean proves an unconditional reduction, \lean{lower_reduction}, and its contrapositive under the conjecture, \lean{lower}. From a deterministic range-LIS structure whose exponents violate
\cref{thm:lower}, it constructs a correct OMv algorithm with total time $O(n^{3-\eps})$ for some $\eps>0$. The construction includes the step from OMv to
vector-matrix-vector products of Henzinger et al.~\cite{HKNS15}. Here costs are \emph{declared}: a structure returns a cost with every operation, preprocessing included, and there is no machine model. In \lean{lower} the conjecture is therefore stated for a class of algorithms that must contain the construction for all rational values of its parameters. For
the class of all algorithms with declared costs the conjecture is false, because an algorithm can declare too little, and then \lean{lower} says nothing. So the theorem to read is the reduction. That the construction charges honestly is not checked by Lean. The exponents that the constructed algorithm uses are rational, and its block sizes are defined by integer roots, so they are computable. The structure is assumed to be correct and fast only on non-empty arrays with values in $\{1,\dots,2N\}$ and for queries with $1\le l\le r\le N$.

For randomised structures, \lean{lower_rand_reduction} and \lean{lower_rand} are the corresponding theorems for \cref{thm:lower-rand}, with declared costs and the same restricted inputs. The random bits are a uniform element of a finite set, which may depend on a
given bound on the array length and the number of operations. So a structure with no bound on the number of its random bits is not covered by the formal statement. The assumed bounds on the running times must hold with constants that do not depend on this given bound. So a structure whose running time grows with it, even by a logarithmic factor as in \cref{thm:upper}, is not covered by the formal statement either. The reduction does not charge for drawing random bits or for computing block sizes and budgets.

Small differences between the written and the formal proof are listed in \cref{lower:lean}.

\section{Open problems}\label{sec:open}
\begin{enumerate}[nosep]
\item \textbf{The balanced case.} For equal exponents the truth lies between $1/3$ (under the OMv conjecture) and $3/4$. More generally, a pair $(a,b)$ with $2a+b\ge1$, $a+2b\ge1$ and $b<1$ is open if
$a<3/4$ or $b<3-3a$. In particular we know of no structure with $a+b\le1$ other than the two simple solutions, and we know of no conditional lower bound that excludes $a+b<1$ in general.
\item \textbf{Faster updates.} A special case of the above: our trade-off covers only $a\ge3/4$. Is there a structure with update time $n^{a}$ for some $a<3/4$ and sublinear queries under arbitrary assignments? For insertions only, there is one for every $a>1/2$ (see the related work in \cref{sec:intro}).
\item \textbf{Worst-case and deterministic bounds.} Our updates are amortised, and the structure for long answers is
randomised. Can either be avoided at the same exponents?
\item \textbf{Prefix queries.} Our lower bounds use queries in which both ends vary. For queries $A[1..r]$, and for the LIS of the whole array, we know of no polynomial conditional lower bound for unweighted elements; Gawrychowski and Janczewski~\cite{GJ21lower} state that none was known for the whole array in 2021. The best upper bound is about $\sqrt n$, for the update time of the whole array~\cite{Akiba26dynamic} and for equal update and query times of prefix queries (\cref{pivots:lem-sqrt}).
\end{enumerate}

\section*{Acknowledgements}
This is independent work, done outside any course and without supervision.

\bibliographystyle{plainurl}
\bibliography{refs}
\end{document}